\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,left=27mm,right=27mm,top=28mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{wordremark}{Remark}
\theoremstyle{plain}
\newtheorem*{quotedlemma}{Lemma}

\numberwithin{equation}{section}

\newcommand{\Aut}{\mathop{\mathrm{Aut}}\nolimits}
\newcommand{\Irr}{\mathop{\mathrm{Irr}}\nolimits}
\newcommand{\Epi}{\mathop{\mathrm{Epi}}\nolimits}
\newcommand{\Sym}{\mathop{\mathrm{Sym}}\nolimits}
\newcommand{\im}{\mathop{\mathrm{im}}\nolimits}
\newcommand{\ord}{\mathop{\mathrm{ord}}\nolimits}
\newcommand{\SL}{\mathop{\mathrm{SL}}\nolimits}
\newcommand{\PSL}{\mathop{\mathrm{PSL}}\nolimits}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\liftprop}{\mathsf L}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cts}{\mathrm{cts}}
\newcommand{\fp}{\widehat F}

\begin{document}

\title[Product-preserving lifts]{Product-Preserving Lifts and Symmetric Actions on Finite Simple Quotients}
\author{Fangkai Cai}
\hypersetup{
  pdftitle={Product-Preserving Lifts and Symmetric Actions on Finite Simple Quotients},
  pdfauthor={Fangkai Cai},
  pdfkeywords={Schur multipliers, product-preserving lifts, profinite groups, finite simple groups, permutation actions}
}

\begin{abstract}
We prove a Schur multiplier criterion for lifting prescribed conjugators through every finite extension while preserving the ordered product and generation of tuples, together with an equivalent counting criterion. For free profinite groups of finite rank and profinite free products of finitely many finite cyclic groups, we prove that the automorphisms fixing the product of the generators and preserving their conjugacy classes induce the full product of symmetric groups on their orbits of open normal subgroups with nonabelian finite simple quotients.
\end{abstract}


\maketitle

\section{Introduction}

\subsection{Motivation}

Wolfgang Gasch\"utz proved in
\emph{Zu einem von B.~H. und H.~Neumann gestellten Problem} \cite{Gaschutz}
that a generating $n$-tuple of a quotient lifts to a generating $n$-tuple
of any finite group generated by $n$ elements. Ido Efrat's
\emph{Lifting of generating subgroups} \cite{Efrat} gives an analogue for
families of subgroups whose conjugated images still generate the quotient.

Vladimir Drinfeld introduced the profinite Grothendieck--Teichm\"uller
group $\widehat{\mathrm{GT}}$ in \cite{Drinfeld}. David Harbater and
Leila Schneps studied the larger group $\widehat{\mathrm{GT}}_{\mathrm{gen}}$
in \cite{HarbaterSchneps}. Vasily Dolgushev and Jacob Guynee call it
gentle GT \cite{DolgushevGuynee}. This inclusion led us to ask when
prescribed conjugators lift through finite extensions while preserving
generation and the ordered product.

The preprint \cite{QuadraticGT} reports a separation by quadratic
characters. Its Lemma~3.1 uses character counts for peripheral triples,
and Proposition~3.2 gives a central-quotient lifting criterion for the
rank-two free profinite group and the profinite modular group.
Theorem~\ref{main:finite} below gives a Schur multiplier criterion for
arbitrary marked generating tuples and counts factorizations by ordered
product and generated subgroup.

\subsection{Main results}

For $x,h\in G$ and $H\leq G$, write $x^h=h^{-1}xh$,
$[x,h]=x^{-1}h^{-1}xh$ and $x^H=\{x^h:h\in H\}$.
We write $G^{\ab}$ for the abelianization of $G$ and
$\langle x_1,\ldots,x_n\rangle$ for the subgroup generated by $x_1,\ldots,x_n$.

For a finite group $J$ and $n\geq1$, let $\mathcal D_n(J)$ be the set of pairs
$(j,c)\in J^n\times J^n$ satisfying
$$
\langle j_1,\ldots,j_n\rangle=\langle j_1^{c_1},\ldots,j_n^{c_n}\rangle=J,
\qquad
\prod_{i=1}^n j_i^{c_i}=\prod_{i=1}^n j_i.
$$
Let $(j,c)\in\mathcal D_n(J)$ and $\pi:G\twoheadrightarrow J$ be an epimorphism of finite groups.
Suppose $a_1,\ldots,a_n$ are lifts of $j_1,\ldots,j_n$ generating $G$. The problem is to find lifts $h_i$ of $c_i$ such that
$$
\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G,
\qquad
\prod_{i=1}^n a_i^{h_i}=\prod_{i=1}^n a_i.
$$

The choice of conjugators matters even if $j_i^{c_i}=j_i$ for all $i$.
If $\ker\pi\leq Z(G)$, two lifts of $c_i$ differ by a central element
and give the same conjugate of $a_i$.
In Example~\ref{ex:marked-A5}, two choices of conjugators fix the same
generators of $A_5$, but give the products $AB$ and $-AB$ for lifts
$A,B$ in $\SL_2(\F_5)$. In the second case no change of lifts of the
conjugators can restore the product $AB$.

Write $M(G)=H_2(G,\Z)$ for the Schur multiplier of a finite group $G$.
Recall that a Schur cover is a finite central extension $E$ of $J$ with
kernel $Z\leq [E,E]$ in which the canonical map
$$
M(J)\xrightarrow{\theta_E} Z
$$
in the homology exact sequence is an isomorphism (Section~\ref{sec:obstruction}).
Choose a Schur cover $E$ of $J$ and use $\theta_E$ to identify $M(J)$ with $Z$.
For lifts $b_i,v_i\in E$ of $j_i,c_i$, respectively, put
$$
\delta(j,c)=\left(\prod_{i=1}^n b_i^{v_i}\right)\left(\prod_{i=1}^n b_i\right)^{-1}\in Z=M(J).
$$
By Lemma~\ref{lem:obstruction}, the resulting class in $M(J)$ is independent of the cover and the lifts.

Any lifts $b_i$ of the $j_i$ generate $E$. Indeed, if $K=\langle b_1,\ldots,b_n\rangle$,
then $E=KZ$ and $Z\leq[E,E]=[K,K]\leq K$.
Solvability in every finite extension therefore forces $\delta(j,c)=1$.
Theorem~\ref{main:finite} shows that this condition suffices even for
extensions with nonabelian kernel.

For the counting criterion, let $\pi$ be any epimorphism of a finite group
$G$ onto $J$ with kernel $N$. Choose lifts $a_i,u_i$ of $j_i,c_i$,
respectively. Here $N$ need not be central and the $a_i$ need not generate $G$.
Write
$$
O_i=a_i^N,\qquad O'_i=(a_i^{u_i})^N=\{a_i^h:\pi(h)=c_i\},
\qquad \cO=(O_i)_i,\quad \cO'=(O'_i)_i.
$$
For $g\in G$ and $H\leq G$, denote by $T_{\cO}(g;H)$ the set of
\emph{generating factorizations of $g$ in $H$} with factors in $\cO$,
$$
T_{\cO}(g;H)=\{(x_1,\ldots,x_n)\in O_1\times\cdots\times O_n:
x_1\cdots x_n=g,\ \langle x_1,\ldots,x_n\rangle=H\}.
$$
Replacing $O_i$ by $O'_i$ gives $T_{\cO'}(g;H)$.
If the $a_i$ generate $G$ and $g=a_1\cdots a_n$, then
$(a_1,\ldots,a_n)\in T_{\cO}(g;G)$.
A factorization in $T_{\cO'}(g;G)$ gives the required conjugates of the $a_i$.

\begin{maintheorem}[Product-preserving lifting criterion]\label{thm:lifting}\label{main:finite}
Let $(j,c)\in\mathcal D_n(J)$. The following conditions are equivalent.
\begin{enumerate}
\item $\delta(j,c)=1$.
\item For every epimorphism $\pi:G\twoheadrightarrow J$ of finite groups with kernel $N$, choice of lifts $a_i\in\pi^{-1}(j_i)$, $u_i\in\pi^{-1}(c_i)$, and pair $g\in G$, $H\leq G$,
\begin{equation}\label{eq:exact-count}
|T_{\cO}(g;H)|=|T_{\cO'}(g;H)|,
\end{equation}
with $\cO,\cO'$ as above.
\item For every epimorphism $\pi:G\twoheadrightarrow J$ of finite groups and generating tuple $(a_1,\ldots,a_n)$ of $G$ satisfying $\pi(a_i)=j_i$, there exist $h_i\in G$ such that
$$
\pi(h_i)=c_i,\qquad \prod_{i=1}^n a_i^{h_i}=\prod_{i=1}^n a_i,\qquad
\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G.
$$
\end{enumerate}
\end{maintheorem}

The link between existence and counting in Theorem~\ref{main:finite}
also occurs in the work of Turaev \cite[Theorems~1.1--1.2]{Turaev}.
He uses cohomology classes to determine whether boundary sections of a
surface fibration extend over the surface and to count bubble-equivalence
classes of extensions. Funar and Pagotto \cite[Propositions~3.6--3.7]{FunarPagotto}
use relative Schur classes to study lifts of surface-group epimorphisms
in sufficiently large genus. Here a single Schur class at a fixed length
$n$ determines whether the counts agree in every finite extension of $J$.

For $P\trianglelefteq J$, put
$$
\mathcal D_n(J,P)=\mathcal D_n(J)\cap(J^n\times P^n).
$$
By Theorem~\ref{thm:range},
$$
\{\delta(j,c):n\geq1,\ (j,c)\in\mathcal D_n(J,P)\}
=\ker(M(J)\to M(J/P)).
$$

We say that $(J,P)$ has the \emph{product-preserving lifting property}
$\liftprop(J,P)$ if $\delta(j,c)=1$ for all $n\geq1$ and $(j,c)\in\mathcal D_n(J,P)$.
A finite group $P$ has the \emph{universal product-preserving lifting property}
$\liftprop(P)$ if $\liftprop(J,P)$ holds in every finite group $J$ containing $P$ as a normal subgroup.

\begin{maintheorem}[Characterization of superperfectness]\label{thm:superperfect}\label{main:superperfect}
Let $P$ be a finite group. The following conditions are equivalent:
\begin{enumerate}
\item $\liftprop(P)$ holds;
\item $\liftprop(P\times P,P\times1)$ holds;
\item $H_1(P,\Z)=H_2(P,\Z)=0$ (that is, $P$ is superperfect).
\end{enumerate}
\end{maintheorem}

A hat on a discrete group denotes its profinite completion. Write $\fp_n$ for the free profinite group of rank $n$ and $\amalg$ for the profinite free product. Generation in profinite groups is understood topologically, and all homomorphisms are continuous.

Cohen and Vigdorovich \cite[Section~1]{CohenVigdorovich} study the lifting of topological generators of connected Lie groups. They also note that the continuous automorphism group of $\fp_n$ acts transitively on its epimorphisms onto a finite group.

Suppose
$$
\Gamma=\fp_n\qquad\text{or}\qquad
\Gamma=C_{m_1}\amalg\cdots\amalg C_{m_n},
$$
with distinguished generators $x_1,\ldots,x_n$.

Write $\Aut_{\cts}(\Gamma)$ for the group of continuous automorphisms of $\Gamma$. For $w=x_1\cdots x_n$, define
$$
\cA_\Gamma=\{\alpha\in\Aut_{\cts}(\Gamma):
\alpha(w)=w,\ \alpha(x_i)\in x_i^\Gamma\text{ for all }i\}.
$$
Let $q:\Gamma\twoheadrightarrow J$ be an epimorphism onto a finite group and $j_i=q(x_i)$. Suppose $(j,c)\in\mathcal D_n(J)$. Theorem~\ref{thm:profinite-realization} gives
$$
\delta(j,c)=1
\quad\Longleftrightarrow\quad
\exists\alpha\in\cA_\Gamma,\ h_i\in\Gamma:
\ \alpha(x_i)=x_i^{h_i},\ q(h_i)=c_i\quad(1\leq i\leq n).
$$

Let $S$ be a nonabelian finite simple group and
$$
\Omega_S=\{K\trianglelefteq\Gamma:K\text{ open},\ \Gamma/K\cong S\}.
$$
The group $\cA_\Gamma$ acts on $\Omega_S$ by $\alpha\cdot K=\alpha(K)$.

\begin{maintheorem}[Independent symmetric actions]\label{thm:symmetric}\label{main:symmetric}
Let $\Gamma$ and $\cA_\Gamma$ be as above. For every nonabelian finite simple
group $S$,
\begin{equation}\label{eq:full-image}
\im(\cA_\Gamma\longrightarrow\Sym(\Omega_S))
=\prod_{O\in\Omega_S/\cA_\Gamma}\Sym(O),
\end{equation}
where $\Omega_S/\cA_\Gamma$ denotes the set of orbits and each factor acts on $O$
and fixes $\Omega_S\setminus O$.
For any finite collection of nonabelian finite simple isomorphism types,
the image of the joint action is the product of the indicated symmetric groups.
These actions induce a continuous epimorphism
\begin{equation}\label{eq:all-simple-quotients}
\cA_\Gamma\twoheadrightarrow\prod_{[S]}
\prod_{O\in\Omega_S/\cA_\Gamma}\Sym(O),
\end{equation}
where $[S]$ ranges over all nonabelian finite simple
isomorphism types.
\end{maintheorem}

For each $S$, one may choose an arbitrary permutation on every
orbit in $\Omega_S$. The choices can be made independently
for nonisomorphic simple groups, and a single element of
$\cA_\Gamma$ realizes all these permutations at the same time.

Wood \cite[Sections~2--3]{Wood} constructs a lifting invariant using reduced Schur covers and relates it to braid orbits. James, Magaard and Shpectorov \cite{JamesMagaardShpectorov} classify the Hurwitz components for $A_5$ using the lift invariant. Proposition~\ref{prop:orbit} gives an orbit criterion in terms of the ordered products, the conjugacy classes of the generator images and the reduced Schur multiplier.

For $\Gamma=C_2\amalg C_2\amalg C_2$, the $A_5$-quotient kernels split into two orbits of sizes $9$ and $10$, according as the image of $w$ has order $3$ or $5$. The images of the pure braid group $P_3$ and $\cA_\Gamma$ on these two orbits are $A_9\times A_{10}$ and $S_9\times S_{10}$, respectively (Section~\ref{sec:A5}).

Let $\Gamma=C_3\amalg C_2$. For every sufficiently large multiple $m$ of $84$, Theorem~\ref{thm:alternating} gives an orbit of $d_m$ kernels of $A_m$ quotients of homogeneous $(2,3,7)$ cycle types, with $d_m\to\infty$. The joint permutation action and sign maps give, for some $m_0$,
$$
\cA_\Gamma\twoheadrightarrow
\prod_{\substack{84\mid m\\m\geq m_0}}S_{d_m}
\twoheadrightarrow\prod_{\mathbb N}C_2.
$$
In particular, $\cA_\Gamma$ has quotients $C_2^r$ for arbitrarily large $r$, so it is not topologically finitely generated.

OpenAI's ChatGPT was used to assist with drafting and revising this manuscript.

\section{Marked conjugations and the Schur obstruction}

\label{sec:obstruction}

Let $J$ be a finite group and $n\geq1$. For $j=(j_1,\ldots,j_n)$ and
$c=(c_1,\ldots,c_n)$ in $J^n$, write $j_i'=j_i^{c_i}$ and $j'=(j_i')_i$.
Define
\begin{equation}\label{eq:standing}
\mathcal D_n(J)=
\left\{(j,c)\in J^n\times J^n:
\begin{gathered}
\langle j_1,\ldots,j_n\rangle
=\langle j_1',\ldots,j_n'\rangle=J,\\
j_1\cdots j_n=j_1'\cdots j_n'
\end{gathered}
\right\}.
\end{equation}
We call the $c_i$ the \emph{markings}.

\subsection{The intrinsic obstruction}

Recall that a central extension
$$
1\longrightarrow Z\longrightarrow E\xrightarrow{p}J\longrightarrow1
$$
is a stem extension if $Z\leq[E,E]$. The five-term exact sequence associated with the Lyndon--Hochschild--Serre spectral sequence gives
$$
H_2(E,\Z)\longrightarrow M(J)\xrightarrow{\theta_E}Z
\longrightarrow H_1(E,\Z)\longrightarrow H_1(J,\Z)\longrightarrow0.
$$
Let $J=F/R$ be a free presentation and $\pi_F:F\twoheadrightarrow J$ the quotient map. Since $F$ is free, there exists a homomorphism $\lambda:F\to E$ with $p\lambda=\pi_F$. By the Hopf formula \cite[Theorem~3.19]{Webb},
\begin{equation}\label{eq:hopf}
M(J)\cong\frac{R\cap[F,F]}{[F,R]}.
\end{equation}
Under this identification, the map $\theta_E$ is given by \cite[p.~31]{BeylTappe}
$$
\theta_E(r[F,R])=\lambda(r)\qquad(r\in R\cap[F,F]).
$$
A Schur cover of $J$ is a finite central stem extension for which $\theta_E$ is an isomorphism. Every finite group has a Schur cover \cite[Section~2]{Moravec}.

For $(j,c)\in\mathcal D_n(J)$, choose a Schur cover $p:E\twoheadrightarrow J$ with kernel $Z$ and lifts $b_i,v_i\in E$ of $j_i,c_i$, respectively. Define
\begin{equation}\label{eq:obstruction}
\delta(j,c)=
\left(\prod_{i=1}^n b_i^{v_i}\right)
\left(\prod_{i=1}^n b_i\right)^{-1}
\in Z=M(J).
\end{equation}

If $\delta(j,c)\ne1$, no lifts of the $c_i$ in $E$ can make the product of the conjugates equal to the original product. Theorem~\ref{thm:lifting} shows that $\delta(j,c)=1$ is sufficient for the required lifts to exist in every finite extension of $J$.

\begin{example}[An unchanged tuple with nontrivial obstruction]
\label{ex:marked-A5}
Let $\F_5$ be the field with five elements. In $E=\SL_2(\F_5)$, the group of determinant-one matrices, take
$$
A=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\qquad
B=\begin{pmatrix}1&1\\0&1\end{pmatrix},
\qquad
D=\begin{pmatrix}2&0\\0&3\end{pmatrix}.
$$
For $J=\PSL_2(\F_5)\cong A_5$, write $\bar x$ for the image of $x\in E$ in $J$. Let
$$
(j_1,j_2)=(\overline A,\overline B),\qquad
(c_1,c_2)=(\overline D,1).
$$
The elements $A,B$ lift $j_1,j_2$, and $D,I$ lift $c_1,c_2$. Since $A^D=-A$, $(j_1^{c_1},j_2^{c_2})=(j_1,j_2)$.
The matrices $B^k,(B^k)^A$ for $0\leq k<5$ are the upper and lower elementary unipotent matrices in $E$. Since $A^2=-I$, $\langle A,B\rangle=\langle -A,B\rangle=E$.
The canonical projection $p$ is a Schur cover with kernel $\{I,-I\}$.
We have
$$
\delta(j,c)=(-AB)(AB)^{-1}=-I.
$$
For $c'=(1,1)$, $\delta(j,c')=1$.
\end{example}

The definition of $\delta(j,c)$ applies whenever $\prod_{i=1}^n j_i^{c_i}=\prod_{i=1}^n j_i$.

\begin{lemma}\label{lem:obstruction}
The element $\delta(j,c)\in Z=M(J)$ is independent of the chosen lifts and, under the canonical identifications, of the Schur cover. It is natural under homomorphisms of the underlying finite groups.

For any central extension
$$
1\longrightarrow A\longrightarrow L\longrightarrow J
\longrightarrow1,
$$
not necessarily finite, there exists a canonical homomorphism
$\theta_L:M(J)\to A$ such that, for arbitrary lifts
$\widehat j_i,\widehat c_i\in L$,
\begin{equation}\label{eq:central-evaluation}
\left(\prod_{i=1}^n\widehat j_i^{\widehat c_i}\right)
\left(\prod_{i=1}^n\widehat j_i\right)^{-1}
=\theta_L\bigl(\delta(j,c)\bigr).
\end{equation}
If $L=E$ is a Schur cover, then $\theta_E$ is an isomorphism.
\end{lemma}

\begin{proof}
Let $J=F/R$ be a free presentation, where $F$ is a discrete free group of finite rank. Choose lifts $\widehat j_i,\widehat c_i\in F$ and define
$$
d=\left(\prod_{i=1}^n\widehat j_i^{\widehat c_i}\right)
\left(\prod_{i=1}^n\widehat j_i\right)^{-1}.
$$
Since $\prod_{i=1}^n j_i^{c_i}=\prod_{i=1}^n j_i$, we have $d\in R$. In $F^{\ab}$ we have $\overline{\widehat j_i^{\widehat c_i}}=\overline{\widehat j_i}$, so $\overline d=1$. Thus $d\in R\cap[F,F]$. By \eqref{eq:hopf}, put $\Xi(j,c)=d[F,R]\in M(J)$.

Let $Q=F/[F,R]$, and denote the images of $\widehat j_i$ and $\widehat c_i$ in $Q$ by $x_i$ and $y_i$, respectively. Any other choices of lifts have images $x_i a_i$ and $y_i b_i$ in $Q$, where $a_i,b_i\in R/[F,R]$. Since $R/[F,R]\subseteq Z(Q)$,
$$
(x_i a_i)^{y_i b_i}=x_i^{y_i}a_i.
$$
Hence
$$
\begin{aligned}
&\left(\prod_{i=1}^n(x_i a_i)^{y_i b_i}\right)
\left(\prod_{i=1}^n x_i a_i\right)^{-1}\\
&\quad=\left(\prod_{i=1}^n x_i^{y_i}\right)
\left(\prod_{i=1}^n a_i\right)
\left(\prod_{i=1}^n a_i\right)^{-1}
\left(\prod_{i=1}^n x_i\right)^{-1}\\
&\quad=\left(\prod_{i=1}^n x_i^{y_i}\right)
\left(\prod_{i=1}^n x_i\right)^{-1}.
\end{aligned}
$$
Thus $\Xi(j,c)$ is independent of the chosen lifts.

Let $\phi:J\to J'$ be a homomorphism, and choose a free presentation $J'=F'/R'$. Since $F$ is free, there exists a homomorphism $\widetilde\phi:F\to F'$ lifting $\phi$. We have $\widetilde\phi(R)\subseteq R'$, and hence
$$
\begin{aligned}
\widetilde\phi(R\cap[F,F])&\subseteq R'\cap[F',F'],\\
\widetilde\phi([F,R])&\subseteq[F',R'].
\end{aligned}
$$
The Hopf formula gives the homomorphism
$$
\begin{aligned}
\frac{R\cap[F,F]}{[F,R]}&\longrightarrow
\frac{R'\cap[F',F']}{[F',R']},\\
r[F,R]&\longmapsto\widetilde\phi(r)[F',R'].
\end{aligned}
$$
We have
$$
\widetilde\phi(d)=
\left(\prod_{i=1}^n\widetilde\phi(\widehat j_i)^{\widetilde\phi(\widehat c_i)}\right)
\left(\prod_{i=1}^n\widetilde\phi(\widehat j_i)\right)^{-1}.
$$
Since $\widetilde\phi(\widehat j_i)$ and $\widetilde\phi(\widehat c_i)$ are lifts of $\phi(j_i)$ and $\phi(c_i)$, respectively,
$$
\begin{aligned}
M(\phi)(\Xi(j,c))
&=\widetilde\phi(d)[F',R']\\
&=\Xi(\phi(j),\phi(c)).
\end{aligned}
$$
For $\phi=\mathop{\mathrm{id}}\nolimits_J$ and two different free presentations of $J$, this equality shows that $\Xi(j,c)$ is independent of the chosen presentation.

Consider a central extension
$$
1\longrightarrow A\longrightarrow L\xrightarrow{p}J\longrightarrow1.
$$
Choose lifts in $L$ of the images of a free basis of $F$. These lifts determine a homomorphism $\lambda:F\to L$ such that $p\circ\lambda$ is the presentation map $F\to J$.

For every $r\in R$, we have $\lambda(r)\in A$. Since $A\subseteq Z(L)$,
$$
\lambda([f,r])=[\lambda(f),\lambda(r)]=1
$$
for all $f\in F$ and $r\in R$. Thus $\lambda$ kills $[F,R]$ and defines a homomorphism
$$
\begin{aligned}
\theta_L:M(J)&\longrightarrow A,\\
r[F,R]&\longmapsto\lambda(r).
\end{aligned}
$$

Let $\lambda':F\to L$ be another lift of the presentation map. For each $f\in F$, there exists $a(f)\in A$ such that $\lambda'(f)=\lambda(f)a(f)$. Since $A\subseteq Z(L)$,
$$
\begin{aligned}
\lambda(fg)a(fg)
&=\lambda'(fg)\\
&=\lambda'(f)\lambda'(g)\\
&=\lambda(f)a(f)\lambda(g)a(g)\\
&=\lambda(fg)a(f)a(g).
\end{aligned}
$$
The identity $a(fg)=a(f)a(g)$ shows that $a:F\to A$ is a homomorphism. Since $A$ is abelian, $a(f)=1$ for every $f\in[F,F]$. In particular,
$$
\lambda'(r)=\lambda(r)
\qquad(r\in R\cap[F,F]).
$$
Therefore, $\theta_L$ is independent of the chosen lifts of the free basis.
For another free presentation $J=F'/R'$, let $u:F\to F'$ lift $\mathop{\mathrm{id}}\nolimits_J$ and $\lambda_0:F'\to L$ lift the presentation map. Since $\lambda_0u$ and $\lambda$ both lift the presentation $F\to J$,
$$
\lambda_0(u(r))=\lambda(r)\qquad(r\in R\cap[F,F]).
$$
Since $u$ lifts the identity on $J$, the classes $r[F,R]$ and
$u(r)[F',R']$ represent the same element of $M(J)$.
Both presentations give the same homomorphism $\theta_L$.

By definition,
$$
\begin{aligned}
\theta_L(\Xi(j,c))
&=\lambda(d)\\
&=\left(\prod_{i=1}^n\lambda(\widehat j_i)^{\lambda(\widehat c_i)}\right)
\left(\prod_{i=1}^n\lambda(\widehat j_i)\right)^{-1}.
\end{aligned}
$$
Any other lifts $\widetilde j_i,\widetilde c_i\in L$ are of the form
$$
\widetilde j_i=\lambda(\widehat j_i)a_i,
\qquad
\widetilde c_i=\lambda(\widehat c_i)b_i,
$$
where $a_i,b_i\in A$. Since $A\subseteq Z(L)$, the same cancellation of the factors $a_i$ gives
$$
\left(\prod_{i=1}^n\widetilde j_i^{\widetilde c_i}\right)
\left(\prod_{i=1}^n\widetilde j_i\right)^{-1}
=\theta_L(\Xi(j,c)).
$$

Finally, take $L=E$ to be a Schur cover with kernel $Z$. By \eqref{eq:obstruction},
$$
\delta(j,c)=\Xi(j,c)
$$
under the canonical identification $Z=M(J)$. This completes the proof of the lemma.
\end{proof}

\subsection{The exact counting criterion}\label{sec:counting-criterion}
Let $(j,c)\in\mathcal D_n(J)$.
Let $\pi:G\twoheadrightarrow J$ be an epimorphism of finite groups with kernel $N$. Let $a_i\in\pi^{-1}(j_i)$ and $u_i\in\pi^{-1}(c_i)$ be arbitrary lifts. The corresponding $N$-conjugacy orbits are
$$
O_i=a_i^N;\qquad O'_i=(a_i^{u_i})^N.
$$
Any other lift of $c_i$ has the form $u_i t$ with $t\in N$. Since
$$
(a_i^{u_i t})^N=((a_i^{u_i})^t)^N=(a_i^{u_i})^N,
$$
the orbit $O'_i$ depends only on $a_i$ and $c_i$.
For subsets $O_1,\ldots,O_n\subseteq G$, write $\cO=(O_1,\ldots,O_n)$. For $g\in G$ and $H\leq G$, let
$$
T_{\cO}(g;H)=\left\{(x_i)_i\in\prod_{i=1}^n O_i:
\prod_{i=1}^n x_i=g;\ \langle x_1,\ldots,x_n\rangle=H\right\}.
$$
Let $J$ be a finite group, $n\geq1$, and $(j,c)\in\mathcal D_n(J)$.
Theorem~\ref{thm:lifting} states that the following conditions are equivalent:
\begin{enumerate}
\item $\delta(j,c)=1$.
\item For every epimorphism $\pi:G\twoheadrightarrow J$ of finite groups with kernel $N$, every choice of lifts $a_i,u_i\in G$ of $j_i,c_i$, and all $g\in G$, $H\leq G$,
$$
|T_{\cO}(g;H)|=|T_{\cO'}(g;H)|,
$$
where $O_i=a_i^N$ and $O'_i=(a_i^{u_i})^N$.
\item For every epimorphism $\pi:G\twoheadrightarrow J$ of finite groups and every generating tuple $(a_1,\ldots,a_n)$ of $G$ with $\pi(a_i)=j_i$, there exist $h_i\in G$ such that
$$
\pi(h_i)=c_i,\qquad
\prod_{i=1}^n a_i^{h_i}=\prod_{i=1}^n a_i,\qquad
\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G.
$$
\end{enumerate}
The proof is given in Section~\ref{sec:finite-proof}.

In Example~\ref{ex:marked-A5}, take $\pi:E\twoheadrightarrow J$, $(a_1,a_2)=(A,B)$ and $(u_1,u_2)=(D,I)$. Then
$$
|T_{\cO}(AB;E)|=1,\qquad |T_{\cO'}(AB;E)|=0.
$$

\section{Proof of Theorem A}\label{sec:finite-proof}

Suppose $(j,c)\in\mathcal D_n(J)$. Let $\pi:G\twoheadrightarrow J$ be an epimorphism of finite groups with kernel $N$, and let $a_i,u_i\in G$ be arbitrary lifts of $j_i,c_i$, respectively. Write $\delta=\delta(j,c)$ and
$$
O_i=a_i^N,\qquad O'_i=(a_i^{u_i})^N.
$$

\subsection{Group algebras and invariant blocks}
Let $P_i\subseteq\pi^{-1}(j_i)$ be a union of $N$-conjugacy orbits, and put $P'_i=P_i^{u_i}$. Since $N$ is normal in $G$, each $P'_i$ is a union of $N$-conjugacy orbits in $\pi^{-1}(j'_i)$.

Let $X_i,Y_i\in\C[G]$ be given by
$$
X_i=\sum_{a\in P_i}a,\qquad
Y_i=u_i^{-1}X_i u_i=\sum_{a\in P'_i}a.
$$
Expanding the product amounts to choosing one summand from each $X_i$.
Thus
$$
\prod_{i=1}^n X_i=\sum_{(x_1,\ldots,x_n)\in P_1\times\cdots\times P_n}x_1\cdots x_n.
$$
The coefficient of $g$ counts the choices with $x_1\cdots x_n=g$.
The corresponding coefficient for the $Y_i$ counts the choices in
$P'_1\times\cdots\times P'_n$. Since the elements of $G$ form a basis of
$\C[G]$, the counts agree for all $g\in G$ if and only if
\begin{equation}\label{eq:group-algebra-equality}
\prod_{i=1}^n X_i=\prod_{i=1}^n Y_i.
\end{equation}

For $t\in J$, let $\C[\pi^{-1}(t)]$ denote the complex linear span of $\pi^{-1}(t)$ in $\C[G]$. Since $P_i$ and $P'_i$ are stable under conjugation by $N$, for all $s\in N$,
$$
s^{-1}X_i s=X_i,\qquad s^{-1}Y_i s=Y_i.
$$
Consequently,
$$
\begin{aligned}
X_i&\in C_{\C[G]}(\C[N])\cap\C[\pi^{-1}(j_i)],\\
Y_i&\in C_{\C[G]}(\C[N])\cap\C[\pi^{-1}(j'_i)],
\end{aligned}
$$
where $C_{\C[G]}(\C[N])$ denotes the subalgebra of elements of $\C[G]$ commuting with every element of $\C[N]$.

Write $\Irr(N)$ for the set of irreducible complex characters of $N$. For $\chi\in\Irr(N)$, let $e_\chi$ be the corresponding primitive central idempotent of $\C[N]$. If $v\in\pi^{-1}(t)$, conjugation by $v$ permutes these idempotents. Define the action of $J$ on $\Irr(N)$ by
$$
ve_\chi v^{-1}=e_{t\cdot\chi}.
$$
Any other lift of $t$ has the form $vs$ with $s\in N$. Since $e_\chi\in Z(\C[N])$,
$$
(vs)e_\chi(vs)^{-1}=ve_\chi v^{-1}.
$$
This defines an action of $J$ independent of the chosen lifts.

For $v\in\pi^{-1}(t)$ we have $ve_\chi=e_{t\cdot\chi}v$.
By linearity, for every $X\in\C[\pi^{-1}(t)]$,
$$
Xe_\chi=e_{t\cdot\chi}X.
$$
If $X$ commutes with $\C[N]$, then $Xe_\chi=e_\chi X$ and $e_\chi^2=e_\chi$, so
$$
e_\chi X=e_\chi Xe_\chi
=e_\chi e_{t\cdot\chi}X.
$$
Since distinct primitive central idempotents of $\C[N]$ have product zero,
\begin{equation}\label{eq:nonfixedzero}
e_\chi X=0\qquad\text{if }t\cdot\chi\ne\chi.
\end{equation}

Let $\Irr(N)^J$ denote the set of characters fixed by $J$. For every $\chi\notin\Irr(N)^J$, there exist $i,k$ such that
$$
j_i\cdot\chi\ne\chi,\qquad j'_k\cdot\chi\ne\chi,
$$

By \eqref{eq:nonfixedzero}, $e_\chi X_i=e_\chi Y_k=0$.
Since $e_\chi$ commutes with every $X_l$ and $Y_l$,
\begin{equation}\label{eq:supported-invariant}
e_\chi\prod_{l=1}^n X_l=e_\chi\prod_{l=1}^n Y_l=0
\qquad(\chi\notin\Irr(N)^J).
\end{equation}

Since $\sum_{\chi\in\Irr(N)}e_\chi=1$, it remains to compare the two
products in the blocks corresponding to $J$-invariant characters.
\subsection{A central extension in each invariant block}
Let $\chi\in\Irr(N)^J$ and $e=e_\chi$. Since $vev^{-1}=e$ for all $v\in G$, we have $e\in Z(\C[G])$. Let $B=e\C[N]$. Then
$$
B\cong M_{\chi(1)}(\C),\qquad 1_B=e.
$$

We have $G=\bigsqcup_{s\in J}\pi^{-1}(s)$ and
$e\C[\pi^{-1}(s)]\subseteq\C[\pi^{-1}(s)]$. Hence
\begin{equation}\label{eq:grading}
e\C[G]=\bigoplus_{s\in J}e\C[\pi^{-1}(s)].
\end{equation}
The product of elements in the summands of degrees $s$ and $t$ lies in the summand of degree $st$.

Let $v_s\in\pi^{-1}(s)$ be arbitrary lifts for $s\in J$. We may take $v_1=1$ and define $V_s=ev_s$. In $e\C[G]$, we have $V_s^{-1}=ev_s^{-1}$ and $V_s B V_s^{-1}=B$, since $N\trianglelefteq G$.

By the Skolem--Noether theorem \cite[Lemma~11.6.2, Tag~074R]{StacksSkolem},
every $\C$-algebra automorphism of a full matrix algebra over $\C$ is inner.
Conjugation by $V_s$ restricts to such an automorphism of $B$, so
there exists $L_s\in B^\times$ such that
$$
V_s bV_s^{-1}=L_s bL_s^{-1}
\qquad(b\in B).
$$
We may take $L_1=e$ and define
$$
T_s=L_s^{-1}V_s,\qquad s\in J.
$$
For every $b\in B$,
$$
T_s bT_s^{-1}
=L_s^{-1}V_s bV_s^{-1}L_s=b.
$$
Thus $T_s\in(e\C[G])^\times$ has degree $s$ and commutes with $B$; moreover, $T_1=e$.

Since $\pi^{-1}(s)=Nv_s$ and $L_s\in B^\times$,
$$
e\C[\pi^{-1}(s)]=BV_s=BT_s.
$$
For $b_0,b\in B$, we have
$$
(b_0T_s)b= b_0bT_s,\qquad
b(b_0T_s)=bb_0T_s.
$$
Since $T_s$ is invertible, $b_0T_s$ commutes with every element of $B$ if and only if $b_0\in Z(B)=\C e$. Thus
\begin{equation}\label{eq:centralizer-line}
\{U\in e\C[\pi^{-1}(s)]:Ub=bU\text{ for every }b\in B\}
=\C T_s.
\end{equation}

We define
$$
D_\chi=\bigsqcup_{s\in J}\C^\times T_s.
$$
If $U\in\C^\times T_s$ and $W\in\C^\times T_t$, then $UW$ is a unit of degree $st$ commuting with $B$. By \eqref{eq:centralizer-line}, $UW\in\C^\times T_{st}$. Likewise, $U^{-1}$ is of degree $s^{-1}$ and commutes with $B$, so $U^{-1}\in\C^\times T_{s^{-1}}$. Since $T_1=e$, the set $D_\chi$ is a group.

The degree map
$$
D_\chi\twoheadrightarrow J,\qquad zT_s\longmapsto s,
$$
has kernel $\C^\times e\subseteq Z(D_\chi)$. Thus the map $z\mapsto ze$ gives the central extension
\begin{equation}\label{eq:central-extension-block}
1\longrightarrow\C^\times
\xrightarrow{z\mapsto ze} D_\chi\longrightarrow J\longrightarrow1.
\end{equation}

For $u\in\pi^{-1}(t)$, the element $L=euT_t^{-1}$ is a unit of degree $1$, hence $L\in B^\times$ and $eu=LT_t$. If $U\in e\C[G]$ commutes with $B$, then
$$
(eu)^{-1}U(eu)
=T_t^{-1}L^{-1}ULT_t
=T_t^{-1}UT_t.
$$
Now $eX_i$ lies in the summand of degree $j_i$ and commutes with $B$. By \eqref{eq:centralizer-line}, $eX_i=\lambda_iT_{j_i}$ for some $\lambda_i\in\C$, and
$$
eY_i=(eu_i)^{-1}(eX_i)(eu_i)
=\lambda_i T_{j_i}^{T_{c_i}}.
$$
By Lemma~\ref{lem:obstruction}, the central extension \eqref{eq:central-extension-block} satisfies
$$
\prod_{i=1}^n T_{j_i}^{T_{c_i}}
=\theta_{D_\chi}(\delta)\prod_{i=1}^n T_{j_i}.
$$
Since $e=e_\chi$ is a central idempotent,
\begin{equation}\label{eq:block-identity}
\begin{aligned}
e_\chi\prod_{i=1}^n Y_i
&=\prod_{i=1}^n(eY_i)
 =\left(\prod_{i=1}^n\lambda_i\right)\prod_{i=1}^n T_{j_i}^{T_{c_i}}\\
&=\theta_{D_\chi}(\delta)
  \left(\prod_{i=1}^n\lambda_i\right)\prod_{i=1}^n T_{j_i}\\
&=\theta_{D_\chi}(\delta)e_\chi\prod_{i=1}^n X_i.
\end{aligned}
\end{equation}
Equation \eqref{eq:block-identity} also holds when some $\lambda_i=0$.

Suppose $\delta=1$. By \eqref{eq:supported-invariant} for $\chi\notin\Irr(N)^J$ and \eqref{eq:block-identity} for $\chi\in\Irr(N)^J$,
$$
e_\chi\prod_{i=1}^n Y_i=e_\chi\prod_{i=1}^n X_i
\qquad(\chi\in\Irr(N)).
$$
Since $\sum_{\chi\in\Irr(N)}e_\chi=1$, we have
$$
\prod_{i=1}^n Y_i
=\sum_{\chi\in\Irr(N)}e_\chi\prod_{i=1}^n Y_i
=\sum_{\chi\in\Irr(N)}e_\chi\prod_{i=1}^n X_i
=\prod_{i=1}^n X_i.
$$

\eqref{eq:supported-invariant} and \eqref{eq:block-identity} give
\begin{equation}\label{eq:fixed-block-criterion}
\begin{aligned}
\prod_{i=1}^n X_i=\prod_{i=1}^n Y_i
\quad\Longleftrightarrow\quad&
\theta_{D_\chi}(\delta)=1\\
&\text{for every }\chi\in\Irr(N)^J
\text{ such that }e_\chi\prod_{i=1}^n X_i\ne0.
\end{aligned}
\end{equation}
Indeed, for each invariant $\chi$, the two products have the same $e_\chi$-component if and only if
$$
\bigl(\theta_{D_\chi}(\delta)-1\bigr)e_\chi\prod_{i=1}^n X_i=0.
$$
If $\delta=1$, the two families of orbit unions give the same number
of factorizations of each $g\in G$, without any restriction on the
subgroup generated by the factors.
\subsection{Recovering the exact generated subgroup}
For $H\leq G$ and $g\in G$, we define
$$
F_{\cO}(g;H)
=\#\left\{(x_i)_i\in\prod_{i=1}^n(O_i\cap H):\prod_{i=1}^n x_i=g\right\},
$$
and define $F_{\cO'}(g;H)$ in the same way.

If $F_{\cO}(g;H)>0$, choose $x_i\in O_i\cap H$ with
$x_1\cdots x_n=g$. Then $g\in H$ and
$\pi(H)$ contains $j_i=\pi(x_i)$ for every $i$, so $\pi(H)=J$.
The same argument applies to $F_{\cO'}(g;H)$. Hence
$$
F_{\cO}(g;H)=F_{\cO'}(g;H)=0
\qquad\text{if }\pi(H)\ne J\text{ or }g\notin H.
$$
It remains to consider $\pi(H)=J$ and $g\in H$. Let $v_i\in H\cap\pi^{-1}(c_i)$ be arbitrary lifts. Then $v_i=u_i t_i$ for some $t_i\in N$. Since $O_i^{u_i}$ is an $N$-orbit and $v_i\in H$,
$$
(O_i\cap H)^{v_i}
=O_i^{v_i}\cap H
=(O_i^{u_i})^{t_i}\cap H
=O'_i\cap H.
$$
Both $O_i\cap H$ and $O'_i\cap H$ are unions of $(H\cap N)$-conjugacy orbits. If $\delta(j,c)=1$, the products of the orbit sums for $O_i\cap H$
and $O'_i\cap H$ agree in $\C[H]$ by the preceding subsection.
Comparing the coefficients of $g$ gives
$$
F_{\cO}(g;H)=F_{\cO'}(g;H).
$$

We have the disjoint union
$$
\left\{(x_i)_i\in\prod_{i=1}^n(O_i\cap H):\prod_{i=1}^n x_i=g\right\}
=\bigsqcup_{K\leq H}T_{\cO}(g;K).
$$
Hence
\begin{equation}\label{eq:subgroup-inversion}
F_{\cO}(g;H)=\sum_{K\leq H}|T_{\cO}(g;K)|,
\end{equation}
and the same equality holds for $\cO'$. We prove \eqref{eq:exact-count} by induction on $|H|$, with the empty sum for $H=1$.
$$
\begin{aligned}
|T_{\cO}(g;H)|-|T_{\cO'}(g;H)|
={}&F_{\cO}(g;H)-F_{\cO'}(g;H)\\
&-\sum_{K<H}\bigl(|T_{\cO}(g;K)|-|T_{\cO'}(g;K)|\bigr)\\
={}&0,
\end{aligned}
$$
This proves (1)$\Rightarrow$(2).

\begin{remark}[Exact counts]
Let $\pi$, $\cO$, and $\cO'$ be as in Theorem~\ref{thm:lifting}(2).
By \eqref{eq:subgroup-inversion} and induction on $|H|$, \eqref{eq:exact-count} holds for all $g\in G$, $H\leq G$ if and only if
$$
F_{\cO}(g;H)=F_{\cO'}(g;H)
\qquad(\pi(H)=J,\ g\in H).
$$
By \eqref{eq:fixed-block-criterion}, this is equivalent to the block criterion for $\pi|_H$ and the orbit unions $O_i\cap H$, $O'_i\cap H$ for every $H\leq G$ such that $\pi(H)=J$.
\end{remark}

\subsection{Necessity and cyclic central witnesses}
Suppose (2) holds and $\langle a_1,\ldots,a_n\rangle=G$. For $g=\prod_{i=1}^n a_i$, \eqref{eq:exact-count} gives
$$
|T_{\cO'}(g;G)|=|T_{\cO}(g;G)|\geq1.
$$

For any $(x_i)_i\in T_{\cO'}(g;G)$, there exists $t_i\in N$ such that
$$
x_i=(a_i^{u_i})^{t_i}=a_i^{u_i t_i}.
$$
For $h_i=u_i t_i$, we have
$$
\pi(h_i)=c_i,\qquad
\prod_{i=1}^n a_i^{h_i}=\prod_{i=1}^n x_i=\prod_{i=1}^n a_i,\qquad
\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G.
$$
This proves (2)$\Rightarrow$(3).

Let $p:E\twoheadrightarrow J$ be a Schur cover with kernel $Z$ and canonical isomorphism $\theta_E:M(J)\to Z$ from Lemma~\ref{lem:obstruction}. Let $K=\langle b_1,\ldots,b_n\rangle$, where $b_i\in p^{-1}(j_i)$ are arbitrary lifts. Since $p(K)=J$, we have $E=KZ$, where $Z\subseteq Z(E)$. Hence
$$
[kz,k'z']=[k,k']
\qquad(k,k'\in K,\ z,z'\in Z).
$$
Since $p$ is a stem extension,
$$
Z\subseteq[E,E]=[K,K]\subseteq K,
\qquad E=KZ=K.
$$
Suppose (3) holds. Then there exist $h_i\in E$ such that
$$
p(h_i)=c_i,\qquad \prod_{i=1}^n b_i^{h_i}=\prod_{i=1}^n b_i.
$$
By Lemma~\ref{lem:obstruction},
$$
\delta(j,c)
=\left(\prod_{i=1}^n b_i^{h_i}\right)
\left(\prod_{i=1}^n b_i\right)^{-1}=1.
$$
This proves (3)$\Rightarrow$(1).

Suppose $\delta\ne1$. Let $v_i\in p^{-1}(c_i)$ be arbitrary lifts in the same Schur cover. For the extension $p$ with lifts $b_i,v_i$, let $g=\prod_{i=1}^n b_i$. Since $Z$ is central,
$$
O_i=\{b_i\},\qquad O'_i=\{b_i^{v_i}\},\qquad
\prod_{i=1}^n b_i^{v_i}=\delta(j,c)g\ne g.
$$
Since $\langle b_1,\ldots,b_n\rangle=E$,
$$
|T_{\cO}(g;E)|=1,\qquad
|T_{\cO'}(g;E)|=0.
$$

\begin{wordremark}[Beyond ordered products]
Let $F_n=\langle x_1,\ldots,x_n\rangle$ be the discrete free group and $W\in F_n$. Suppose
$$
\langle j_1,\ldots,j_n\rangle=\langle j_1^{c_1},\ldots,j_n^{c_n}\rangle=J,
\qquad
W(j_1,\ldots,j_n)=W(j_1^{c_1},\ldots,j_n^{c_n}).
$$
For a free presentation $J=F/R$, choose lifts $\widehat j_i,\widehat c_i\in F$ of $j_i,c_i$ and define
$$
d_W=W(\widehat j_1^{\widehat c_1},\ldots,\widehat j_n^{\widehat c_n})
W(\widehat j_1,\ldots,\widehat j_n)^{-1}.
$$
Let $e_i$ be the exponent sum of $x_i$ in $W$. The two values of $W$ have equal images in $J$, and both have image $\prod_{i=1}^n\overline{\widehat j_i}^{e_i}$ in $F^{\ab}$. Thus $d_W\in R\cap[F,F]$. Write
$$
\delta_W=d_W[F,R]\in M(J).
$$

Let $p:L\twoheadrightarrow J$ be a central extension with kernel $A$, and choose lifts $b_i,v_i\in L$ of $j_i,c_i$ respectively. For $z_i,t_i\in A$,
$$
(b_i z_i)^{v_i t_i}=b_i^{v_i}z_i,\qquad
W(b_1z_1,\ldots,b_nz_n)=W(b_1,\ldots,b_n)\prod_{i=1}^n z_i^{e_i}.
$$
Since $F/[F,R]\twoheadrightarrow J$ is a central extension, $d_W[F,R]$ is independent of the chosen lifts and free presentation. For a Schur cover $E\twoheadrightarrow J$, we have
$$
\delta_W=W(b_1^{v_1},\ldots,b_n^{v_n})W(b_1,\ldots,b_n)^{-1}
$$
for any lifts $b_i,v_i\in E$ of $j_i,c_i$.

For a general word, $\delta_W=1$ is not sufficient for universal word-preserving lifts.
Let $\pi:S_3\twoheadrightarrow C_2=\{1,s\}$ be the sign epimorphism,
$a=(1\,2)$, $b=(1\,2\,3)$, $(c_1,c_2)=(1,s)$, and $W=[x_1,x_2]$. Then
$$
(\pi(a),\pi(b))=(\pi(a)^{c_1},\pi(b)^{c_2})=(s,1),
\qquad M(C_2)=\{1\},
$$
so $\delta_W=1$.

For arbitrary $h_1,h_2\in S_3$ satisfying $\pi(h_1)=1$ and $\pi(h_2)=s$, define $a'=a^{h_1}$ and $b'=b^{h_2}$. The element $a'$ is a transposition, and $b'=b^{-1}$ since $h_2$ is odd. Both pairs generate $S_3$. Since every transposition inverts every three-cycle in $S_3$,
$$
\begin{aligned}
W(a,b)&=a^{-1}b^{-1}ab=b^2=b^{-1},\\
W(a',b')&=(a')^{-1}(b')^{-1}a'b'=(b')^2=b\ne W(a,b).
\end{aligned}
$$

For $W=x_1\cdots x_n$, the terms of the product of orbit sums in \eqref{eq:group-algebra-equality} with $P_i=O_i$ are indexed by $\prod_{i=1}^n O_i$. If $x_i$ occurs more than once in $W$, the same element of $O_i$ must be used at each occurrence, whereas multiplication of orbit sums allows a separate choice at each factor.
\end{wordremark}

\begin{corollary}\label{cor:small-witness}
Suppose $\delta(j,c)\ne1$. There exist a finite central stem extension
$\pi:G\twoheadrightarrow J$, with $\ker\pi\cong C_{p^r}$ for some prime $p$
and $r\geq1$, and elements $a_1,\ldots,a_n\in G$ such that
$$
\pi(a_i)=j_i,\qquad \langle a_1,\ldots,a_n\rangle=G,
$$
and
$$
\prod_{i=1}^n a_i^{h_i}\ne\prod_{i=1}^n a_i
\qquad\left(h_i\in\pi^{-1}(c_i),\ 1\leq i\leq n\right).
$$
\end{corollary}
\begin{proof}

Choose a Schur cover $E$ of $J$ with kernel $Z$. Since $Z$ is finite
abelian, we can write
$$
Z=Z_1\times\cdots\times Z_t,
$$
where each $Z_k$ is cyclic of prime-power order. Since
$\delta(j,c)\ne1$, at least one coordinate of $\delta(j,c)$ differs
from $1$. Let $\psi$ be the projection onto the corresponding factor.

Let $K=\ker\psi$ and $G=E/K$. The induced epimorphism $\pi:G\twoheadrightarrow J$ satisfies
$$
\ker\pi=Z/K\cong Z_k,\qquad
Z/K\subseteq Z(G)\cap [G,G],
$$
since $Z\subseteq Z(E)\cap[E,E]$ and $[G,G]=[E,E]K/K$.

Let $b_i,v_i\in E$ be lifts of $j_i,c_i$, respectively, and
$a_i=b_iK$, $L=\langle a_1,\ldots,a_n\rangle$. Since $\pi(L)=J$,
$$
G=L\ker\pi,\qquad
\ker\pi\subseteq[G,G]=[L,L]\subseteq L,
$$
so $L=G$. For every $h_i\in\pi^{-1}(c_i)$, we have
$h_i\in(v_iK)\ker\pi$ and hence $a_i^{h_i}=b_i^{v_i}K$.
By \eqref{eq:central-evaluation},
$$
\left(\prod_{i=1}^n a_i^{h_i}\right)
\left(\prod_{i=1}^n a_i\right)^{-1}
=\delta(j,c)K\ne1.
$$
\end{proof}

\subsection{An example with a nonabelian kernel}\label{sec:s5-counting}
Let $\pi:S_5\twoheadrightarrow C_2$ be the sign epimorphism, $N=A_5$, and
$$
a=(1\ 2\ 3\ 4\ 5),\quad b=(1\ 2\ 3\ 4),\quad
u_1=(1\ 2),\quad u_2=1.
$$
We have
$$
(\pi(a),\pi(b))=(\pi(a^{u_1}),\pi(b^{u_2}))=(1,\pi(b)),
\qquad \langle\pi(b)\rangle=C_2.
$$
Since $M(C_2)=\{1\}$, we have $\delta=1$.

Let $O=a^{A_5}$, $O'=(a^{u_1})^{A_5}$, and $V=b^{A_5}$.
Since
$$
C_{S_5}(a)=\langle a\rangle\subseteq A_5,
\qquad C_{A_5}(b)=\langle b^2\rangle,
$$
we have
$$
|O|=|O'|=60/5=12,\qquad |V|=60/2=30.
$$
If $a^h=a^{u_1}$ for some $h\in A_5$, then
$hu_1^{-1}\in\langle a\rangle\subseteq A_5$, contradicting $u_1\notin A_5$.
Thus $O\cap O'=\varnothing$, $O\cup O'$ consists of all five-cycles,
and $V$ consists of all four-cycles.

For $(x,y)\in O\times V$ or $(x,y)\in O'\times V$, the subgroup
$\langle x,y\rangle$ is computed starting from $\{1\}$ by the recursion
$$
H_0=\{1\},\qquad H_{m+1}=H_m\cup H_mx\cup H_my.
$$
The sequence stabilizes at $\langle x,y\rangle$ since $x,y$ have finite order.
Counting the pairs by $(xy,\langle x,y\rangle)$ gives the following table
(see Appendix~\ref{app:s5-computation}):
$$
\begin{array}{c|r|r|r}
\text{Cycle type of }g & \text{Number of }g
& |T_{(O,V)}(g;S_5)| & |T_{(O',V)}(g;S_5)|\\ \hline
(2,1,1,1)&10&6&6\\
(3,2)&20&6&6\\
(4,1)&30&2&2\\
\text{All other types}&60&0&0
\end{array}
$$
On each side, $10\cdot6+20\cdot6+30\cdot2=240$ of the $360$ pairs generate $S_5$.

Let $H=N_{S_5}(\langle a\rangle)$ and $g=(2\ 3\ 5\ 4)$.
On $\F_5$ (the letter $i$ corresponds to $i-1$), we have
$$
a(z)=z+1,\qquad g(z)=2z.
$$
For $h\in H$, there exists $u\in\F_5^\times$ such that
$hah^{-1}=a^u$. Hence
$$
h(z+1)=h(z)+u,\qquad h(z)=uz+h(0).
$$
Conversely, $h(z)=uz+v$ with $u\ne0$ satisfies $hah^{-1}=a^u$. Thus
$$
H=\{z\mapsto uz+v:u\in\F_5^\times,\ v\in\F_5\},
\qquad
1\longrightarrow\langle a\rangle\longrightarrow H
\xrightarrow{\mu}\F_5^\times\longrightarrow1,
$$
where $\mu(h)=u$.

Since $|\F_5^\times|=4$, the elements of order $5$ in $H$
are precisely the nonidentity elements of $\ker\mu=\langle a\rangle$.

Let $m_k(z)=kz$ for $1\leq k\leq4$. Then
$$
m_k a m_k^{-1}=a^k,\qquad
m_1=1,\quad m_2=g,\quad m_3=g^{-1},\quad m_4=g^2.
$$
Since $C_{S_5}(a)\subseteq A_5$, every permutation conjugating $a$
to $a^k$ has the same sign as $m_k$. The even choices are $m_1$
and $m_4$, so
$$
O\cap H=\{a,a^4\},\qquad O'\cap H=\{a^2,a^3\}.
$$

For $x=a^k$ in either intersection, the unique solution of $xy=g$ is
$$
y=x^{-1}g=a^kga^{-k},\qquad y(z)=2z-k.
$$
The element $y$ is a four-cycle in $H$, so $y\in V\cap H$. Moreover,
$$
\langle x\rangle=\ker\mu,\qquad
\mu(y)=2,\qquad \langle 2\rangle=\F_5^\times.
$$
Hence $\langle x,y\rangle$ contains $\ker\mu$ and maps onto
$\F_5^\times$, giving $\langle x,y\rangle=H$.
Consequently,
$$
|T_{(O,V)}(g;H)|=|T_{(O',V)}(g;H)|=2.
$$

There are $24/4=6$ Sylow $5$-subgroups of $S_5$, with normalizers of order $20$. For $f(z)=uz+v$ with $u\ne1$, let $z_0=v/(1-u)$.
Then $f(z+z_0)-z_0=uz$, so $\ord(f)=\ord(u)$. Therefore
$$
V\cap H=\{z\mapsto uz+v:u\in\{2,3\},\ v\in\F_5\},
\qquad |V\cap H|=10.
$$
For $x\in (O\cup O')\cap H$ and $y\in V\cap H$,
we have $\langle x\rangle=\ker\mu$ and
$\langle\mu(y)\rangle=\F_5^\times$, so $\langle x,y\rangle=H$.
If $K$ is any of the six normalizers, then
$$
\#\{(x,y)\in O\times V:\langle x,y\rangle=K\}
=\#\{(x,y)\in O'\times V:\langle x,y\rangle=K\}=2\cdot10=20,
$$
since conjugation by an odd permutation interchanges $O$ and $O'$. These account for the remaining
$6\cdot20=120$ pairs.
The full tables indexed by $(xy,\langle x,y\rangle)$ agree
(see Appendix~\ref{app:s5-computation}, \texttt{s5\_exact\_counts.py}).

\section{Normal subgroups and the range of obstructions}\label{sec:normal-subgroups}

\subsection{Realizing the relative obstruction}
For finite groups $P\trianglelefteq J$ and $n\geq1$, define
$$
\mathcal D_n(J,P)=\mathcal D_n(J)\cap(J^n\times P^n).
$$
Write
$$
\liftprop(J,P)\quad\Longleftrightarrow\quad
\delta(j,c)=1
\quad\text{for all }n\geq1\text{ and }(j,c)\in\mathcal D_n(J,P).
$$

\begin{theorem}[Range of relative obstructions]\label{thm:range}
Let $J$ be a finite group and $P\trianglelefteq J$. Then
\begin{equation}\label{eq:range}
\{\delta(j,c):n\geq1,\ (j,c)\in\mathcal D_n(J,P)\}
=\ker\bigl(M(J)\longrightarrow M(J/P)\bigr).
\end{equation}
For every $z$ in this kernel, there exist $n\geq1$ and
$(j,c)\in\mathcal D_n(J,P)$ such that
$$
\delta(j,c)=z,\qquad
\prod_{i=1}^n j_i=\prod_{i=1}^n j_i^{c_i}=1.
$$
The following conditions are equivalent:
\begin{enumerate}
\item $\liftprop(J,P)$ holds;
\item $M(J)\to M(J/P)$ is injective;
\item the inflation map $H^2(J/P,\C^\times)\to H^2(J,\C^\times)$,
with trivial coefficients, is surjective.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $J=F/R$ be a free presentation and $R_P$ the inverse image of $P$ in $F$,
so $J/P=F/R_P$. By \eqref{eq:hopf}, the quotient map $q:J\twoheadrightarrow J/P$
induces
$$
\begin{aligned}
M(q):\frac{R\cap[F,F]}{[F,R]}&\longrightarrow
\frac{R_P\cap[F,F]}{[F,R_P]},\\
r[F,R]&\longmapsto r[F,R_P].
\end{aligned}
$$
As $[F,R_P]\subseteq[F,F]$,
\begin{equation}\label{eq:relative-hopf}
\ker M(q)=\frac{R\cap[F,R_P]}{[F,R]}.
\end{equation}
For $(j,c)\in\mathcal D_n(J,P)$, we have $q(c_i)=1$ for all $i$.
By Lemma~\ref{lem:obstruction},
$$
M(q)(\delta(j,c))=\delta(q(j),(1,\ldots,1))=1.
$$

Conversely, let $r\in R\cap[F,R_P]$. We have
$$
[f,s]^{-1}=[f^s,s^{-1}],\qquad
[f,s]^g=[f^g,s^g]\qquad(f,g\in F,\ s\in R_P).
$$
Since $R_P\trianglelefteq F$, we can write
$$
r=\prod_{k=1}^t[f_k,s_k],
\qquad f_k\in F,\quad s_k\in R_P.
$$
Let $z_1,\ldots,z_l\in F$ have images generating $J$, with $l\geq1$,
and denote the image of $f\in F$ in $J$ by $\bar f$. Let
$$
\begin{aligned}
j&=(\bar f_1^{-1},\bar f_1,\ldots,\bar f_t^{-1},\bar f_t,
     \bar z_1^{-1},\bar z_1,\ldots,\bar z_l^{-1},\bar z_l),\\
c&=(1,\bar s_1,\ldots,1,\bar s_t,1,1,\ldots,1,1).
\end{aligned}
$$
Then $n=2(t+l)\geq1$, $c\in P^n$, and
$$
\langle j_1,\ldots,j_n\rangle
=\langle j_1^{c_1},\ldots,j_n^{c_n}\rangle=J,
$$
because both tuples contain $\bar z_1,\ldots,\bar z_l$.
For the corresponding lifts $\widehat j_i,\widehat c_i\in F$,
$$
\begin{aligned}
\prod_{i=1}^n\widehat j_i
&=\prod_{k=1}^t(f_k^{-1}f_k)
  \prod_{a=1}^l(z_a^{-1}z_a)=1,\\
\prod_{i=1}^n\widehat j_i^{\widehat c_i}
&=\prod_{k=1}^t(f_k^{-1}f_k^{s_k})
  \prod_{a=1}^l(z_a^{-1}z_a)
 =\prod_{k=1}^t[f_k,s_k]=r.
\end{aligned}
$$
Since $r\in R$, we have $\prod_{i=1}^n j_i=\prod_{i=1}^n j_i^{c_i}=1$.
Thus $(j,c)\in\mathcal D_n(J,P)$. By \eqref{eq:hopf},
$$
\delta(j,c)=r[F,R].
$$

By \eqref{eq:range}, $\liftprop(J,P)$ holds if and only if $\ker M(q)=\{1\}$.

(2)$\Leftrightarrow$(3): For a finite group $G$, the universal coefficient theorem and the divisibility of $\C^\times$ give the natural isomorphism
$$
H^2(G,\C^\times)\cong
\mathop{\mathrm{Hom}}\nolimits(M(G),\C^\times).
$$
Under these isomorphisms, inflation is the map
$$
\begin{aligned}
\mathop{\mathrm{Hom}}\nolimits(M(J/P),\C^\times)
&\longrightarrow\mathop{\mathrm{Hom}}\nolimits(M(J),\C^\times),\\
\chi&\longmapsto\chi\circ M(q).
\end{aligned}
$$
If $M(q)$ is injective, every $\lambda:M(J)\to\C^\times$
defines a character on $M(q)(M(J))$ by $M(q)(z)\mapsto\lambda(z)$.
Since $\C^\times$ is divisible, this character extends to
$\chi:M(J/P)\to\C^\times$ and $\chi\circ M(q)=\lambda$.
Conversely, if inflation is surjective, then for every $\lambda:M(J)\to
\C^\times$ there exists $\chi:M(J/P)\to\C^\times$ such that
$\lambda=\chi\circ M(q)$. For $z\in\ker M(q)$,
$$
\lambda(z)=\chi(M(q)(z))=1
\qquad\bigl(\lambda\in\mathop{\mathrm{Hom}}\nolimits(M(J),\C^\times)\bigr).
$$
If $z\ne1$, projection onto a cyclic factor in a decomposition of $M(J)$
followed by an embedding into $\C^\times$ gives a character $\lambda$
with $\lambda(z)\ne1$, a contradiction. Hence $\ker M(q)=\{1\}$.
\end{proof}

\subsection{Characterizing superperfectness}
Let $P$ be a finite group. The universal lifting property is given by
$$
\liftprop(P)\quad\Longleftrightarrow\quad
\liftprop(J,P)\text{ holds for every finite group }J\text{ with }P\trianglelefteq J.
$$
Here the quantifier ranges over all finite groups $J$ and all embeddings
$P\hookrightarrow J$ with normal image.

Theorem~\ref{thm:superperfect} states that the following conditions are equivalent:
\begin{enumerate}
\item $\liftprop(P)$ holds;
\item $\liftprop(P\times P,P\times1)$ holds;
\item $H_1(P,\Z)=H_2(P,\Z)=0$ (that is, $P$ is superperfect).
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:superperfect}]
Since $P\times1\cong P$ is normal in $P\times P$, (1) implies (2).

(2)$\Rightarrow$(3): Let $A=P^{\ab}=H_1(P,\Z)$.
By the K\"unneth formula,
\begin{equation}\label{eq:kunnethtwo}
M(P\times P)\cong M(P)\oplus M(P)\oplus
(A\otimes_{\Z} A).
\end{equation}
The projection $p_2:P\times P\twoheadrightarrow P$ induces the projection
onto the second $M(P)$ summand in \eqref{eq:kunnethtwo}, by naturality of the K\"unneth formula.
By Theorem~\ref{thm:range},
$$
0=\ker M(p_2)\cong M(P)\oplus(A\otimes_{\Z}A).
$$
If $A\ne0$, there exists an epimorphism $A\twoheadrightarrow C_p$
for some prime $p$, which induces an epimorphism
$$
A\otimes_{\Z}A\twoheadrightarrow
C_p\otimes_{\Z}C_p\cong C_p,
$$
contradicting $A\otimes_{\Z}A=0$. Thus
$H_1(P,\Z)=H_2(P,\Z)=0$.

(3)$\Rightarrow$(1): Let $J$ be any finite group containing $P$ as a normal subgroup and put $Q=J/P$.
The homological Lyndon--Hochschild--Serre spectral sequence for
$1\to P\to J\to Q\to1$ is
$$
E^2_{a,b}=H_a(Q,H_b(P,\Z))
\quad\Longrightarrow\quad H_{a+b}(J,\Z),
$$
where the action of $Q$ on $H_b(P,\Z)$ is induced by conjugation in $J$.
Since $H_1(P,\Z)=H_2(P,\Z)=0$ and $H_0(P,\Z)=\Z$,
$$
E^2_{1,1}=E^2_{0,2}=0,\qquad E^2_{2,0}=H_2(Q,\Z).
$$
For $r\geq2$, the possible differentials entering and leaving $E^r_{2,0}$ are
$$
E^r_{2+r,1-r}\xrightarrow{d_r}E^r_{2,0}
\xrightarrow{d_r}E^r_{2-r,r-1}.
$$
We have $E^r_{2+r,1-r}=0$ for $r\geq2$,
$E^2_{0,1}=0$, and $E^r_{2-r,r-1}=0$ for $r>2$. Hence
$$
E^\infty_{2,0}=H_2(Q,\Z),\qquad
E^\infty_{1,1}=E^\infty_{0,2}=0.
$$
The filtration $0=F_{-1}\subseteq F_0\subseteq F_1\subseteq
F_2=H_2(J,\Z)$ satisfies
$$
F_0\cong E^\infty_{0,2}=0,\qquad
F_1/F_0\cong E^\infty_{1,1}=0.
$$
The edge homomorphism induced by $J\twoheadrightarrow Q$ is therefore an isomorphism
$$
H_2(J,\Z)\xrightarrow{\sim}E^\infty_{2,0}
=H_2(Q,\Z).
$$
By Theorem~\ref{thm:range}, $\liftprop(J,P)$ holds for every such $J$. Hence $\liftprop(P)$ holds.
\end{proof}

\begin{example}\label{ex:non-superperfect}
Let $J=S_3\times C_3$ and $P=A_3\times C_3\cong C_3\times C_3$.
Then $P\trianglelefteq J$ and $P\not\subseteq Z(J)$, since conjugation by
a transposition inverts the elements of $A_3$.
As $M(C_3)=0$, the K\"unneth formula gives
$$
H_1(P,\Z)\cong C_3\oplus C_3,\qquad
M(P)\cong C_3\otimes_{\Z}C_3\cong C_3.
$$
For the extension $1\to C_3\to S_3\to C_2\to1$, the total-degree-two
terms of the Lyndon--Hochschild--Serre spectral sequence are
$$
\begin{aligned}
E^2_{2,0}&=H_2(C_2,\Z)=0,\\
E^2_{1,1}&=H_1(C_2,H_1(C_3,\Z))=0,\\
E^2_{0,2}&=H_0(C_2,H_2(C_3,\Z))=0.
\end{aligned}
$$
Here $H_2(C_m,\Z)=0$ for cyclic groups, and
$H_1(C_2,H_1(C_3,\Z))$ is annihilated by both $2$ and $3$.
We obtain $M(S_3)=0$.
Since $S_3^{\ab}\cong C_2$,
$$
M(J)\cong M(S_3)\oplus M(C_3)\oplus
(C_2\otimes_{\Z}C_3)=0.
$$
By Theorem~\ref{thm:range}, $\liftprop(J,P)$ holds, although $H_1(P,\Z)\ne0$.
\end{example}

By Theorem~\ref{thm:range},
$$
\liftprop(P,P)\Longleftrightarrow M(P)=0.
$$

\section{Compatible profinite realizations}\label{sec:profinite}

\subsection{Compactness and the automorphism criterion}
\begin{proposition}\label{prop:compactness}
Let $\Gamma$ be a profinite group topologically generated by $x_1,\ldots,x_n$,
$q:\Gamma\twoheadrightarrow J$ a continuous epimorphism onto a finite group,
$j_i=q(x_i)$, and $w=x_1\cdots x_n$.
Suppose $(j,c)\in\mathcal D_n(J)$ and $\delta(j,c)=1$.
There exist $h_1,\ldots,h_n\in\Gamma$ such that
\begin{equation}\label{eq:profinite-lift}
q(h_i)=c_i,\qquad \prod_{i=1}^n x_i^{h_i}=w,\qquad
\langle x_1^{h_1},\ldots,x_n^{h_n}\rangle=\Gamma.
\end{equation}
\end{proposition}
\begin{proof}
Let $H=\prod_{i=1}^n q^{-1}(c_i)\subseteq\Gamma^n$. For every open normal subgroup
$U\trianglelefteq\Gamma$ contained in $\ker q$, let
$$
H_U=\left\{(h_i)_i\in H:
\prod_{i=1}^n x_i^{h_i}U=wU,\quad
\langle x_i^{h_i}U:1\leq i\leq n\rangle=\Gamma/U\right\}.
$$
The set $H$ is compact, and $H_U$ is clopen in $H$ since its defining
conditions depend only on $(h_iU)_i\in(\Gamma/U)^n$.
The induced epimorphism $\Gamma/U\twoheadrightarrow J$ satisfies
$$
x_iU\longmapsto j_i,\qquad \langle x_1U,\ldots,x_nU\rangle=\Gamma/U.
$$
By Theorem~\ref{thm:lifting}, $H_U\ne\varnothing$.

For any finite family $U_1,\ldots,U_r$ of such subgroups, let
$U=\bigcap_{a=1}^r U_a$. Projection from $\Gamma/U$ onto each $\Gamma/U_a$
gives
$$
\varnothing\ne H_U\subseteq\bigcap_{a=1}^r H_{U_a}.
$$
By compactness, $\bigcap_U H_U\ne\varnothing$.
Let $(h_i)_i\in\bigcap_U H_U$ and $K=\langle x_1^{h_1},\ldots,x_n^{h_n}\rangle$, We have
$$
\left(\prod_{i=1}^n x_i^{h_i}\right)w^{-1}\in\bigcap_U U,
\qquad KU=\Gamma\quad\text{for every }U.
$$
For every open normal subgroup $V\trianglelefteq\Gamma$, take
$U=V\cap\ker q$. Then
$$
\bigcap_U U=\{1\},\qquad
K=\bigcap_U KU=\Gamma,
$$
where the second equality uses that $K$ is closed. Since $(h_i)_i\in H$,
this proves \eqref{eq:profinite-lift}.
\end{proof}

An assignment $x_i\mapsto g_i$ in a profinite group extends uniquely to
a continuous homomorphism from $\fp_n$. For
$C_{m_1}\amalg\cdots\amalg C_{m_n}$, the corresponding condition is
$g_i^{m_i}=1$ for every $i$.

\begin{theorem}[Marked profinite realization]\label{thm:profinite-realization}
Let
$$
\Gamma=\fp_n\qquad\text{or}\qquad
\Gamma=C_{m_1}\amalg\cdots\amalg C_{m_n},
$$
with distinguished generators $x_1,\ldots,x_n$, where each $m_i$ is a positive integer.
Let $w=x_1\cdots x_n$, $q:\Gamma\twoheadrightarrow J$ a continuous epimorphism
onto a finite group, and $j_i=q(x_i)$. Suppose $(j,c)\in\mathcal D_n(J)$.
Then $\delta(j,c)=1$ if and only if there exist
$\alpha\in\Aut_{\cts}(\Gamma)$ and $h_1,\ldots,h_n\in\Gamma$
such that
\begin{equation}\label{eq:marked-auto}
\alpha(x_i)=x_i^{h_i},\qquad q(h_i)=c_i,\qquad \alpha(w)=w.
\end{equation}
If $\beta\in\Aut(J)$ satisfies $\beta(j_i)=j_i^{c_i}$ for every $i$,
then $q\alpha=\beta q$ for every such $\alpha$.
\end{theorem}
\begin{proof}
Suppose $\delta(j,c)=1$ and let $h_i$ satisfy \eqref{eq:profinite-lift}.
In the cyclic free product case,
$$
(x_i^{h_i})^{m_i}=(x_i^{m_i})^{h_i}=1.
$$
By the universal properties, there exists a continuous endomorphism
$\alpha$ of $\Gamma$ with $\alpha(x_i)=x_i^{h_i}$. We have
$$
\alpha(w)=\prod_{i=1}^n x_i^{h_i}=w,\qquad
\im\alpha=\langle x_1^{h_1},\ldots,x_n^{h_n}\rangle=\Gamma,
$$
since $\im\alpha$ is closed. Finitely generated profinite groups
are Hopfian \cite[Proposition~2.5.2]{Ribes}, so $\alpha\in\Aut_{\cts}(\Gamma)$.

Conversely, suppose $\alpha,h_i$ satisfy \eqref{eq:marked-auto}.
Let $p:E\twoheadrightarrow J$ be a Schur cover with kernel $Z$,
$\theta_E:M(J)\xrightarrow{\sim} Z$, and lifts $b_i\in p^{-1}(j_i)$.

If $\Gamma=\fp_n$, there exists a continuous homomorphism
$f:\Gamma\to E$ with $f(x_i)=b_i$. Since $pf=q$,
$p(f(h_i))=c_i$, and
$$
\prod_{i=1}^n b_i^{f(h_i)}=f(\alpha(w))=f(w)=\prod_{i=1}^n b_i.
$$
By \eqref{eq:central-evaluation}, $\delta(j,c)=1$.

Suppose $\Gamma=C_{m_1}\amalg\cdots\amalg C_{m_n}$.
Since $j_i^{m_i}=1$, we have $b_i^{m_i}\in Z$.
Let $d_i=\ord(b_i^{m_i})$ and
$A=\prod_{i=1}^n\langle t_i\rangle$, where $\ord(t_i)=m_i d_i$.
In $A$, each $t_i$ denotes the element with all other coordinates equal to $1$.
Let
\begin{equation}\label{eq:corrected-cover}
L=(E\times A)/D,\qquad
D=\langle(b_i^{m_i},t_i^{m_i}):1\leq i\leq n\rangle.
\end{equation}
Since $D\subseteq Z\times A\subseteq Z(E\times A)$, the epimorphism
$E\times A\twoheadrightarrow J$, $(e,t)\mapsto p(e)$, induces a finite central extension
$$
1\longrightarrow (Z\times A)/D\longrightarrow L
\xrightarrow{\rho}J\longrightarrow1.
$$
If $(e,1)\in D$, then for some $k_1,\ldots,k_n\in\Z$,
$$
(e,1)=\prod_{i=1}^n(b_i^{m_i},t_i^{m_i})^{k_i}
=\left(\prod_{i=1}^n b_i^{m_i k_i},\prod_{i=1}^n t_i^{m_i k_i}\right).
$$
The second coordinate gives $t_i^{m_i k_i}=1$ for each $i$, so
$d_i\mid k_i$ and $b_i^{m_i k_i}=1$. Thus $e=1$ and the homomorphism
$\iota:E\to L$, $e\mapsto(e,1)D$, is injective.

We denote the images of $b_i$ and $t_i$ in $L$ by the same symbols. Since
$$
(b_i t_i)^{m_i}=(b_i^{m_i},t_i^{m_i})D=D,
$$
there exists a continuous homomorphism
$f:\Gamma\to L$ with $f(x_i)=b_i t_i$. We have $\rho f=q$ and, by \eqref{eq:marked-auto},
$$
\begin{aligned}
f(\alpha(w))&=\prod_{i=1}^n (b_i t_i)^{f(h_i)}
             =\left(\prod_{i=1}^n b_i^{f(h_i)}\right)\left(\prod_{i=1}^n t_i\right),\\
f(w)&=\prod_{i=1}^n(b_i t_i)
     =\left(\prod_{i=1}^n b_i\right)\left(\prod_{i=1}^n t_i\right).
\end{aligned}
$$
Since $\alpha(w)=w$,
\begin{equation}\label{eq:cancel-auxiliary}
\prod_{i=1}^n b_i^{f(h_i)}=\prod_{i=1}^n b_i
\end{equation}
in $L$. Let $v_i\in E$ satisfy $p(v_i)=c_i$. Then
$$
\rho(f(h_i))=q(h_i)=c_i=\rho(\iota(v_i)),
$$
so $f(h_i)=\iota(v_i)z_i$ for some $z_i\in\ker\rho\subseteq Z(L)$.
By \eqref{eq:central-evaluation} and \eqref{eq:cancel-auxiliary},
$$
\iota(\delta(j,c))
=\left(\prod_{i=1}^n b_i^{f(h_i)}\right)
 \left(\prod_{i=1}^n b_i\right)^{-1}=1.
$$
Since $\iota$ is injective, $\delta(j,c)=1$.

If $\beta(j_i)=j_i^{c_i}$ for every $i$, then
$$
q\alpha(x_i)=q(x_i^{h_i})=j_i^{c_i}=\beta q(x_i)
\qquad(1\leq i\leq n).
$$
The continuous homomorphisms $q\alpha$ and $\beta q$ agree on the
topological generators of $\Gamma$, so $q\alpha=\beta q$.
\end{proof}

\subsection{One change of variables for all finite extensions}
\begin{corollary}[Compatible tuple bijections]\label{cor:compatible-bijection}
Suppose $(j,c)\in\mathcal D_n(J)$, $j'_i=j_i^{c_i}$, and $\delta(j,c)=1$.
There exist $h_1,\ldots,h_n\in\fp_n$ such that for every epimorphism
$\pi:G\twoheadrightarrow J$ of finite groups, the map
\begin{equation}\label{eq:uniform-bijection}
\begin{aligned}
\Phi_G:\prod_{i=1}^n\pi^{-1}(j_i)&\longrightarrow\prod_{i=1}^n\pi^{-1}(j'_i),\\
(y_i)_i&\longmapsto(y_i^{f_y(h_i)})_i,
\end{aligned}
\end{equation}
where $f_y:\fp_n\to G$ is determined by $f_y(x_i)=y_i$, is a bijection
satisfying
$$
\prod_{i=1}^n y_i'=\prod_{i=1}^n y_i,\qquad
\langle y_1',\ldots,y_n'\rangle=\langle y_1,\ldots,y_n\rangle
\qquad(y'=\Phi_G(y)).
$$
For the orbits $\cO=(O_i)_i$, $\cO'=(O'_i)_i$ of Theorem~\ref{thm:lifting},
$\Phi_G$ restricts to a bijection
$$
T_{\cO}(g;H)\longrightarrow T_{\cO'}(g;H)
\qquad(g\in G,\ H\leq G).
$$
If $\pi':G'\twoheadrightarrow J$ is another epimorphism of finite groups
and $\varphi:G\to G'$ is a homomorphism satisfying $\pi'\varphi=\pi$, then
$$
\Phi_{G'}((\varphi(y_i))_i)=(\varphi(y'_i))_i
\qquad(y'=\Phi_G(y)).
$$
\end{corollary}
\begin{proof}
Let $q:\fp_n\twoheadrightarrow J$ be defined by $q(x_i)=j_i$.
By Theorem~\ref{thm:profinite-realization}, there exist $\alpha\in\Aut_{\cts}(\fp_n)$
and $h_i\in\fp_n$ satisfying \eqref{eq:marked-auto}. Let $q'=q\alpha$; then
$q'(x_i)=j'_i$.

For $y\in\prod_{i=1}^n\pi^{-1}(j_i)$, we have $\pi f_y=q$ and
$$
(f_y\alpha)(x_i)=y_i^{f_y(h_i)},\qquad \pi f_y\alpha=q'.
$$
For $y'=\Phi_G(y)$ we therefore have $f_{y'}=f_y\alpha$. Conversely, if
$y'\in\prod_{i=1}^n\pi^{-1}(j'_i)$, then
$$
\pi f_{y'}\alpha^{-1}=q,\qquad
y_i=(f_{y'}\alpha^{-1})(x_i)\in\pi^{-1}(j_i).
$$
Since $f_y=f_{y'}\alpha^{-1}$, the inverse of $\Phi_G$ is
$$
\Phi_G^{-1}(y')=\bigl(f_{y'}\alpha^{-1}(x_i)\bigr)_i.
$$

Let $w=x_1\cdots x_n$. We have
$$
\begin{aligned}
\prod_{i=1}^n y_i'&=f_y\alpha(w)=f_y(w)=\prod_{i=1}^n y_i,\\
\langle y_1',\ldots,y_n'\rangle
&=\im(f_y\alpha)=\im(f_y)
=\langle y_1,\ldots,y_n\rangle.
\end{aligned}
$$
Let $N=\ker\pi$, $a_i\in\pi^{-1}(j_i)$, $u_i\in\pi^{-1}(c_i)$,
$O_i=a_i^N$, and $O'_i=(a_i^{u_i})^N$.
If $y_i\in O_i$, write $y_i=a_i^{t_i}$ with $t_i\in N$.
Since $\pi f_y(h_i)=q(h_i)=c_i$, we have
$f_y(h_i)=u_i s_i$ for some $s_i\in N$. Hence
$$
y_i'=a_i^{t_i u_i s_i}
=(a_i^{u_i})^{u_i^{-1}t_i u_i s_i}\in O'_i.
$$

For the inverse map, let $k_i=\alpha^{-1}(h_i)^{-1}$.
Since $\alpha(x_i)=h_i^{-1}x_i h_i$,
$$
\alpha^{-1}(x_i)=x_i^{k_i},\qquad
q'(k_i)=q(h_i)^{-1}=c_i^{-1}.
$$
If $y'_i\in O'_i$, write $y'_i=(a_i^{u_i})^{t_i'}$ with $t_i'\in N$.
We have $\pi f_{y'}(k_i)=c_i^{-1}$, so
$$
(f_{y'}\alpha^{-1})(x_i)
=(y_i')^{f_{y'}(k_i)}
=a_i^{u_i t_i' f_{y'}(k_i)}\in O_i,
$$
because $\pi(u_i t_i' f_{y'}(k_i))=c_i c_i^{-1}=1$.
We have
$$
\Phi_G\left(\prod_{i=1}^n O_i\right)=\prod_{i=1}^n O'_i,
\qquad
\Phi_G\bigl(T_{\cO}(g;H)\bigr)=T_{\cO'}(g;H).
$$

For $\varphi:G\to G'$ with $\pi'\varphi=\pi$, the homomorphisms
$f_{(\varphi(y_i))_i}$ and $\varphi f_y$ agree on all $x_i$, so
$$
\begin{aligned}
\Phi_{G'}((\varphi(y_i))_i)
&=(\varphi(y_i)^{\varphi(f_y(h_i))})_i\\
&=(\varphi(y_i^{f_y(h_i)}))_i
=(\varphi(y_i'))_i.
\end{aligned}
$$
\end{proof}

\section{Unmarked tuples and reduced Schur multipliers}\label{sec:unmarked}
Let $J$ be a finite group, $P\trianglelefteq J$, and $j,j'\in J^n$ for some $n\geq1$.
Suppose $(j,c)\in\mathcal D_n(J,P)$ for some $c$ with
$j'_i=j_i^{c_i}$ for every $i$.

Let $p:E\twoheadrightarrow J$ be a Schur cover with kernel $M(J)$, using the
canonical isomorphism $\theta_E$ of Lemma~\ref{lem:obstruction}. For $b_i\in p^{-1}(j_i)$ and
$t\in C_J(j_i)\cap P$, define
$$
\eta_i(t)=[b_i,\widetilde t],\qquad \widetilde t\in p^{-1}(t).
$$
We have $p([b_i,\widetilde t])=[j_i,t]=1$, so $\eta_i(t)\in M(J)\subseteq Z(E)$.
For $z,z'\in M(J)$, $[b_i z,\widetilde t z']=[b_i,\widetilde t]$.
Thus $\eta_i(t)$ is independent of the lifts.
For $t,u\in C_J(j_i)\cap P$, we have
$$
\begin{aligned}
b_i^{\widetilde t\widetilde u}
&=(b_i\eta_i(t))^{\widetilde u}
=b_i\eta_i(u)\eta_i(t),\\
\eta_i(tu)&=\eta_i(t)\eta_i(u).
\end{aligned}
$$
Each $\eta_i:C_J(j_i)\cap P\to M(J)$ is therefore a homomorphism, and
\begin{equation}\label{eq:reduction-subgroup}
B_{j,P}=\prod_{i=1}^n\eta_i(C_J(j_i)\cap P)\leq M(J).
\end{equation}

\begin{proposition}[The obstruction for unmarked tuples]\label{prop:unmarked}
Let $J,P,j,j'$ be as above and $c\in P^n$ satisfy $j'_i=j_i^{c_i}$ for every $i$.
Write $\delta=\delta(j,c)$. Then
\begin{equation}\label{eq:obstruction-coset}
\{\delta(j,c'):c'\in P^n,\ j_i^{c'_i}=j'_i\text{ for every }i\}
=\delta B_{j,P}.
\end{equation}
The following conditions are equivalent:
\begin{enumerate}
\item $\delta\in B_{j,P}$;
\item there exists $c'\in P^n$ with $j_i^{c'_i}=j'_i$ for every $i$
such that for every epimorphism $\pi:G\twoheadrightarrow J$ of finite groups
and every generating tuple $(a_i)_i$ of $G$ with $\pi(a_i)=j_i$, there exist $h_i\in G$ with
$$
\pi(h_i)=c'_i,\qquad \prod_{i=1}^n a_i^{h_i}=\prod_{i=1}^n a_i,\qquad
\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G.
$$
\end{enumerate}
If $\Gamma$ is one of the groups in Theorem~\ref{thm:profinite-realization}, with distinguished generators
$x_i$, $w=x_1\cdots x_n$ and $q:\Gamma\twoheadrightarrow J$ satisfying
$q(x_i)=j_i$, these conditions are equivalent to the existence of
$\alpha\in\Aut_{\cts}(\Gamma)$ and $h_i\in\Gamma$
such that
$$
\alpha(w)=w,\qquad \alpha(x_i)=x_i^{h_i},\qquad
q(h_i)\in P,\qquad q\alpha(x_i)=j'_i.
$$
\end{proposition}
\begin{proof}
For $c'_i\in P$,
$$
j_i^{c'_i}=j_i^{c_i}
\quad\Longleftrightarrow\quad
c'_ic_i^{-1}\in C_J(j_i)\cap P.
$$
Thus $c'_i=t_ic_i$ with arbitrary $t_i\in C_J(j_i)\cap P$.
Let $v_i\in p^{-1}(c_i)$ and $\widetilde t_i\in p^{-1}(t_i)$.
Then $\widetilde t_i v_i\in p^{-1}(c'_i)$ and
$$
b_i^{\widetilde t_i v_i}
=(b_i\eta_i(t_i))^{v_i}=b_i^{v_i}\eta_i(t_i).
$$
Since $\eta_i(t_i)\in Z(E)$, \eqref{eq:obstruction} gives
$$
\begin{aligned}
\delta(j,c')
&=\left(\prod_{i=1}^n b_i^{\widetilde t_i v_i}\right)
    \left(\prod_{i=1}^n b_i\right)^{-1}\\
&=\left(\prod_{i=1}^n b_i^{v_i}\right)
    \left(\prod_{i=1}^n b_i\right)^{-1}\prod_{i=1}^n\eta_i(t_i)
=\delta\prod_{i=1}^n\eta_i(t_i).
\end{aligned}
$$
As the $t_i$ vary independently, \eqref{eq:reduction-subgroup} gives \eqref{eq:obstruction-coset}. In particular,
$$
1\in\delta B_{j,P}\quad\Longleftrightarrow\quad\delta\in B_{j,P}.
$$
The remaining assertions follow from Theorems~\ref{thm:lifting} and~\ref{thm:profinite-realization}, respectively,
with the markings $c'$.
\end{proof}

Suppose $P=J$ and let $C=\bigcup_i j_i^J$. If $x=j_i^g$ for $g\in J$,
then $C_J(x)=C_J(j_i)^g$. For $t=u^g$ with $u\in C_J(j_i)$ and lifts
$\widetilde g,\widetilde u\in E$,
$$
[b_i^{\widetilde g},\widetilde u^{\widetilde g}]
=[b_i,\widetilde u]^{\widetilde g}=[b_i,\widetilde u].
$$
Consequently,
$$
B_{j,J}=\langle[\widetilde x,\widetilde t]:
x\in C,\ t\in C_J(x)\rangle,
\qquad
M_C(J)=M(J)/B_{j,J}.
$$
This is the reduced Schur multiplier \cite[Section~2 and Lemma~2.3]{Wood}.
It depends only on $C$, not on the multiplicities or ordering of the $j_i$
or on the class of $\prod_{i=1}^n j_i$.

Let $E_C=E/B_{j,J}$ with induced epimorphism $p_C:E_C\twoheadrightarrow J$.
In each conjugacy class $C_0\subseteq C$, choose $x_0\in C_0$
and $e_0\in E_C$ with $p_C(e_0)=x_0$. Define $s_C:C\to E_C$ by
$$
s_C(x_0^g)=e_0^{\widetilde g},\qquad \widetilde g\in p_C^{-1}(g).
$$
For $z\in\ker p_C\subseteq Z(E_C)$, $e_0^{\widetilde g z}=e_0^{\widetilde g}$. If $x_0^g=x_0^h$, then $gh^{-1}\in C_J(x_0)$
and $[e_0,\widetilde g\widetilde h^{-1}]=1$ in $E_C$ by the definition of $B_{j,J}$.
Hence $e_0^{\widetilde g}=e_0^{\widetilde h}$, so $s_C$ is well-defined.

For the componentwise conjugate tuples $j,j'$, we have
$s_C(j'_i)=s_C(j_i)^{\widetilde c_i}$ for any $\widetilde c_i\in p_C^{-1}(c_i)$.
Let $d_i,v_i\in E$ satisfy $d_iB_{j,J}=s_C(j_i)$ and $p(v_i)=c_i$.
By \eqref{eq:obstruction},
$$
\begin{aligned}
\left(\prod_{i=1}^n s_C(j'_i)\right)\left(\prod_{i=1}^n s_C(j_i)\right)^{-1}
&=\left(\prod_{i=1}^n d_i^{v_i}\right)\left(\prod_{i=1}^n d_i\right)^{-1} B_{j,J}\\
&=\delta B_{j,J}.
\end{aligned}
$$
In particular,
\begin{equation}\label{eq:reduced-cover-test}
\delta B_{j,J}=B_{j,J}
\quad\Longleftrightarrow\quad
\prod_{i=1}^n s_C(j_i)=\prod_{i=1}^n s_C(j'_i)\quad\text{in }E_C.
\end{equation}
If the lift $e_0$ of the representative of $C_0$ is replaced by $e_0z_{C_0}$
with $z_{C_0}\in\ker p_C$, then $s_C(x)$ is replaced by $s_C(x)z_{C_0}$
for every $x\in C_0$. If $s'_C$ denotes the resulting map and $C_i=j_i^J=(j'_i)^J$, then
$$
\prod_{i=1}^n s'_C(j_i)=\left(\prod_{i=1}^n s_C(j_i)\right)\prod_{i=1}^n z_{C_i},
\qquad
\prod_{i=1}^n s'_C(j'_i)=\left(\prod_{i=1}^n s_C(j'_i)\right)\prod_{i=1}^n z_{C_i}.
$$

\section{Independent symmetric actions on simple quotient kernels}\label{sec:simple-quotients}
Let $\Gamma$ be a free profinite group of finite rank or a profinite free product
of finitely many finite cyclic groups, with distinguished generators
$x_1,\ldots,x_n$ and $w=x_1\cdots x_n$. Define
\begin{equation}\label{eq:automorphism-group}
\cA_\Gamma=\{\alpha\in\Aut_{\cts}(\Gamma):
\alpha(w)=w,\ \alpha(x_i)\in x_i^\Gamma\text{ for every }i\}.
\end{equation}
If $\alpha(x_i)=x_i^{h_i}$ and $\beta(x_i)=x_i^{k_i}$ for $\alpha,\beta\in \cA_\Gamma$, then
$$
(\alpha\beta)(x_i)=x_i^{h_i\alpha(k_i)},\qquad
\alpha^{-1}(x_i)=x_i^{\alpha^{-1}(h_i)^{-1}}.
$$
Since $\alpha\beta(w)=\alpha^{-1}(w)=w$, we have $\cA_\Gamma\leq\Aut_{\cts}(\Gamma)$.
For a nonabelian finite simple group $S$, write $\Epi_{\cts}(\Gamma,S)$ for the set of continuous epimorphisms from $\Gamma$ to $S$. Let
\begin{equation}\label{eq:omega}
\Omega_S=\{K\trianglelefteq\Gamma: K\text{ open},\ \Gamma/K\cong S\}
\cong\Epi_{\cts}(\Gamma,S)/\Aut(S),
\end{equation}
where $\Aut(S)$ acts by postcomposition. Two continuous
epimorphisms $q,q':\Gamma\twoheadrightarrow S$ have the same kernel
if and only if $q'=\beta q$ for some $\beta\in\Aut(S)$.
Since each epimorphism is determined by the images of $x_1,\ldots,x_n$,
$|\Omega_S|\leq|S|^n$.
The left action of $\cA_\Gamma$ on $\Omega_S$ is $\alpha\cdot K=\alpha(K)$;
in terms of epimorphisms,
$$
\ker(q\alpha)=\alpha^{-1}(\ker q).
$$

\subsection{Simultaneous realization of quotient maps}
\begin{lemma}[Hall's direct-product lemma]\label{lem:hall}
Let $q_i:\Gamma\twoheadrightarrow S_i$, $1\leq i\leq r$, be epimorphisms
onto nonabelian finite simple groups. If their kernels are pairwise distinct,
then
$$
q=(q_1,\ldots,q_r):\Gamma\longrightarrow\prod_{i=1}^r S_i
$$
is surjective.
\end{lemma}
\begin{proof}
We argue by induction on $r$, starting with $r=1$.
Let $A=\prod_{i<r}S_i$ and $H=q(\Gamma)\leq A\times S_r$.
By induction, both coordinate projections of $H$ onto $A$ and $S_r$ are surjective.
Suppose $H\ne A\times S_r$. By Goursat's lemma, there exist normal subgroups
$N\trianglelefteq A$, $M\trianglelefteq S_r$ and an isomorphism
$A/N\cong S_r/M$. Since $S_r$ is simple, $M=\{1\}$ or $M=S_r$.
The latter would give $H=A\times S_r$. Thus there exists an epimorphism
$\psi:A\twoheadrightarrow S_r$ such that
$$
H=\{(a,\psi(a)):a\in A\}.
$$
For each factor $S_i$ of $A$, we have $\psi(S_i)\trianglelefteq S_r$,
and
$$
S_r=\prod_{i<r}\psi(S_i),\qquad
[\psi(S_i),\psi(S_j)]=\{1\}\quad(i\ne j).
$$
Since $S_r$ is nonabelian simple, exactly one $\psi(S_i)$ equals $S_r$,
and all other images are $\{1\}$. The restriction $\psi_i=\psi|_{S_i}$
is an isomorphism by simplicity of $S_i$. Then $q_r=\psi_i q_i$, contrary
to $\ker q_r\ne\ker q_i$.
\end{proof}
See \cite[Lemma~8]{HallReference}.

For finite groups $A,B$, the K\"unneth formula gives the natural decomposition
$$
M(A\times B)\cong M(A)\oplus M(B)
\oplus\bigl(H_1(A,\Z)\otimes_{\Z}H_1(B,\Z)\bigr).
$$
Since $H_1(S_i,\Z)=0$ for nonabelian finite simple $S_i$, the
coordinate projections $p_i:\prod_{j=1}^r S_j\to S_i$ induce an isomorphism
\begin{equation}\label{eq:product-multiplier}
(M(p_i))_i:M\left(\prod_{i=1}^r S_i\right)
\xrightarrow{\sim}\prod_{i=1}^r M(S_i).
\end{equation}

\begin{proposition}[Finite simultaneous realization]\label{prop:simultaneous}
Let $\Gamma$ be as in \eqref{eq:automorphism-group}, and let
$q_i,q'_i:\Gamma\twoheadrightarrow S_i$, $1\leq i\leq r$,
be continuous epimorphisms onto nonabelian finite simple groups.
Suppose the kernels of the $q_i$ are pairwise distinct, the kernels of
the $q'_i$ are pairwise distinct, and for every $i$ there exists
$\alpha_i\in \cA_\Gamma$ such that $q'_i=q_i\alpha_i$.
Then there exists $\alpha\in \cA_\Gamma$ such that $q'_i=q_i\alpha$ for every $i$.
\end{proposition}
\begin{proof}
Let $J=\prod_{i=1}^r S_i$, $q=(q_i)_i$, and $q'=(q'_i)_i$.
By Lemma~\ref{lem:hall}, $q$ and $q'$ are surjective.
For all $i,\ell$, choose $h_{i\ell}\in\Gamma$ such that
$\alpha_i(x_\ell)=x_\ell^{h_{i\ell}}$, and define
$$
j_\ell=q(x_\ell),\qquad j'_\ell=q'(x_\ell),\qquad
c_\ell=(q_i(h_{i\ell}))_i\in J.
$$
We have
$$
\begin{aligned}
j'_\ell&=(q_i\alpha_i(x_\ell))_i=j_\ell^{c_\ell},\\
\prod_{\ell=1}^n j'_\ell&=q'(w)=(q_i\alpha_i(w))_i=q(w)=\prod_{\ell=1}^n j_\ell,\\
\langle j'_1,\ldots,j'_n\rangle&=\langle j_1,\ldots,j_n\rangle=J.
\end{aligned}
$$
Thus $(j,c)\in\mathcal D_n(J)$. By Lemma~\ref{lem:obstruction} and Theorem~\ref{thm:profinite-realization} applied to $q_i$ and $\alpha_i$,
$$
\begin{aligned}
M(p_i)(\delta(j,c))
&=\delta((p_i(j_\ell))_\ell,(p_i(c_\ell))_\ell)\\
&=\delta((q_i(x_\ell))_\ell,(q_i(h_{i\ell}))_\ell)=1.
\end{aligned}
$$
Hence $\delta(j,c)=1$ by \eqref{eq:product-multiplier}. Theorem~\ref{thm:profinite-realization} provides
$\alpha\in \cA_\Gamma$ with
$$
q\alpha(x_\ell)=j_\ell^{c_\ell}=q'(x_\ell)
\qquad(1\leq\ell\leq n).
$$
Thus $q\alpha=q'$, and $q_i\alpha=q'_i$ for every $i$.
\end{proof}

\subsection{The full permutation image}
Let $\Gamma$ be a free profinite group of finite rank or a profinite free product of finitely many finite cyclic groups, with distinguished generators $x_1,\ldots,x_n$. For every nonabelian finite simple group $S$, Theorem~\ref{thm:symmetric} gives
$$
\im(\cA_\Gamma\longrightarrow\Sym(\Omega_S))
=\prod_{O\in\Omega_S/\cA_\Gamma}\Sym(O),
$$
where $\Omega_S/\cA_\Gamma$ is the set of orbits and the factors act on their respective orbits. For pairwise nonisomorphic nonabelian finite simple groups $S_1,\ldots,S_r$, the image of the joint action is
$$
\prod_{i=1}^r\prod_{O\in\Omega_{S_i}/\cA_\Gamma}\Sym(O).
$$
These actions induce the continuous epimorphism
$$
\cA_\Gamma\twoheadrightarrow\prod_{[S]}
\prod_{O\in\Omega_S/\cA_\Gamma}\Sym(O),
$$
where $[S]$ ranges over the nonabelian finite simple isomorphism types.

\begin{proof}[Proof of Theorem~\ref{thm:symmetric}]
Let $S_1,\ldots,S_r$ be pairwise nonisomorphic nonabelian finite
simple groups and put
$$
\mathcal K=\bigcup_{i=1}^r\Omega_{S_i},
\qquad |\mathcal K|\leq\sum_{i=1}^r|S_i|^n.
$$

Let $\sigma\in\Sym(\mathcal K)$ satisfy $\sigma(O)=O$ for every
$\cA_\Gamma$-orbit $O$ in $\mathcal K$.
For $K\in\Omega_{S_i}$, choose a continuous epimorphism $q_K$ onto $S_i$
with kernel $K$ and $\alpha_K\in\cA_\Gamma$ with
$\alpha_K^{-1}(K)=\sigma^{-1}(K)$. Put $q'_K=q_K\alpha_K$. Then
$$
\ker q_K=K,\qquad \ker q'_K=\sigma^{-1}(K).
$$
The kernels in each family are pairwise distinct.
By Proposition~\ref{prop:simultaneous}, there exists
$\alpha\in\cA_\Gamma$ such that $q_K\alpha=q'_K$ for every
$K\in\mathcal K$. We have
$$
\alpha^{-1}(K)=\ker(q_K\alpha)=\ker q'_K=\sigma^{-1}(K)
\qquad(K\in\mathcal K).
$$
Thus $\alpha(K)=\sigma(K)$ for every $K\in\mathcal K$.

For $d\geq1$, let
$$
U_d=\bigcap_{\substack{K\trianglelefteq\Gamma\text{ open}\\
[\Gamma:K]\leq d}}K.
$$
For a finite group $G$, $|\Epi_{\cts}(\Gamma,G)|\leq |G|^n$. Its indexing subgroups are permuted by
continuous automorphisms, so $U_d$ is open and characteristic. We have
$$
U_{d+1}\subseteq U_d,\qquad
U_{[\Gamma:K]}\subseteq K\quad(K\trianglelefteq\Gamma\text{ open}),
\qquad
\Gamma\cong\varprojlim_{d\geq1}\Gamma/U_d.
$$

For $e\geq d$, let $\rho_{e,d}$ be the natural projection from $\Gamma/U_e$ to
$\Gamma/U_d$. The action on the quotients gives
$$
\Aut_{\cts}(\Gamma)\cong
\left\{(\gamma_d)_{d\geq1}\in\prod_{d\geq1}\Aut(\Gamma/U_d):
\rho_{e,d}\gamma_e=\gamma_d\rho_{e,d}\ \text{for }e\geq d\right\}.
$$
In fact, the inverse family satisfies
$\rho_{e,d}\gamma_e^{-1}=\gamma_d^{-1}\rho_{e,d}$, so the two families
act on the inverse limit by mutually inverse continuous maps.
The compatibility equations are closed conditions on pairs of finite
coordinates.

For $x\in\Gamma$, let $\mathrm{ev}_x(\alpha)=\alpha(x)$. This map is
continuous because $\alpha(x)U_d=\gamma_d(xU_d)$ for each $d$. Then
$$
\cA_\Gamma=\mathrm{ev}_w^{-1}(\{w\})
\cap\bigcap_{i=1}^n\mathrm{ev}_{x_i}^{-1}(x_i^\Gamma).
$$
Since each $x_i^\Gamma$ is compact, this is a closed subgroup of the
compact group $\Aut_{\cts}(\Gamma)$.

For $K\in\Omega_S$, we have $U_{|S|}\subseteq K$. As $U_{|S|}$ is characteristic,
$$
\alpha(K)/U_{|S|}=\gamma_{|S|}(K/U_{|S|}).
$$
The action on the finite set $\Omega_S$ is therefore continuous.
The image of the homomorphism in \eqref{eq:all-simple-quotients} is compact and hence closed.
It projects onto every finite subproduct by the first part of the proof,
so it is dense in the product and equals the whole product.
\end{proof}

In particular, if $K$ and $L$ are distinct elements of the same $\cA_\Gamma$-orbit,
there exists $\alpha\in \cA_\Gamma$ such that
$$
\alpha(K)=L,\qquad \alpha(L)=K,\qquad
\alpha(K')=K'\quad(K'\ne K,L),
$$
where $K'$ ranges over the nonabelian finite simple quotient kernels.

\subsection{The orbit test}
\begin{proposition}[Orbit criterion]\label{prop:orbit}
Let $\Gamma$ and $\cA_\Gamma$ be as in \eqref{eq:automorphism-group}, $S$ a nonabelian finite simple group,
$q,q':\Gamma\twoheadrightarrow S$ continuous epimorphisms, and $a_i=q(x_i)$.
In a Schur cover of $S$, define
$$
B_{a,S}=\prod_{i=1}^n\{[\widetilde a_i,\widetilde t]:t\in C_S(a_i)\}\leq M(S).
$$
Then $\ker q$ and $\ker q'$ lie in the same $\cA_\Gamma$-orbit if and only if
there exists $\beta\in\Aut(S)$ such that
\begin{enumerate}
\item $q(w)=\beta q'(w)$;
\item $\beta q'(x_i)\in a_i^S$ for every $i$;
\item $\delta(a,c)\in B_{a,S}$ for one (equivalently every) tuple
$c\in S^n$ satisfying $a_i^{c_i}=\beta q'(x_i)$ for every $i$.
\end{enumerate}
\end{proposition}
\begin{proof}
Suppose $\alpha\in \cA_\Gamma$ satisfies $\alpha^{-1}(\ker q)=\ker q'$.
Then $q\alpha=\beta q'$ for some $\beta\in\Aut(S)$.
For $h_i\in\Gamma$ with $\alpha(x_i)=x_i^{h_i}$, let $c_i=q(h_i)$.
We have
$$
\beta q'(w)=q\alpha(w)=q(w),\qquad
\beta q'(x_i)=q\alpha(x_i)=a_i^{c_i}.
$$
Hence $(a,c)\in\mathcal D_n(S)$. Theorem~\ref{thm:profinite-realization} gives $\delta(a,c)=1$.

Conversely, suppose $\beta$ satisfies (1)--(3).
By Proposition~\ref{prop:unmarked}, there exist $c_i\in S$ with
$a_i^{c_i}=\beta q'(x_i)$ and $\delta(a,c)=1$.
Since $q$ and $\beta q'$ are surjective and $q(w)=\beta q'(w)$,
$(a,c)\in\mathcal D_n(S)$. Theorem~\ref{thm:profinite-realization} gives $\alpha\in \cA_\Gamma$ such that
$$
q\alpha(x_i)=a_i^{c_i}=\beta q'(x_i)\qquad(1\leq i\leq n).
$$
It follows that $q\alpha=\beta q'$ and
$\alpha^{-1}(\ker q)=\ker q'$. Condition (3) is independent of the choice
of $c$ by \eqref{eq:obstruction-coset}.
\end{proof}

Condition (3) can be tested using \eqref{eq:reduced-cover-test} with $C=\bigcup_i a_i^S$.

\section{Three involutions in \texorpdfstring{$A_5$}{A5}}\label{sec:A5}
Let $\Gamma=C_2\amalg C_2\amalg C_2$ and $w=x_1x_2x_3$.

\subsection{Counting the kernels}
Let $C$ be the class of the $15$ double transpositions in $A_5$.
If $q:\Gamma\twoheadrightarrow A_5$ is a continuous epimorphism, then
$q(x_i)\in C$ for all $i$. Indeed, if some $q(x_i)=1$, then $A_5$ is
generated by two involutions $a,b$, and
$$
b(ab)b=(ab)^{-1},\qquad
[A_5:\langle ab\rangle]\leq2,
$$
which contradicts simplicity of $A_5$.

\begin{lemma}
Three elements $a,b,c\in C$ generate $A_5$ if and only if $abc$ has order $3$ or $5$.
\end{lemma}
\begin{proof}
Suppose $(abc)^2=1$ and let $u=ab$, $v=bc$. Then
$$
bub=u^{-1},\qquad bvb=v^{-1},\qquad
(abc)^2=(ubv)^2=uv^{-1}u^{-1}v=1.
$$
Hence $uv=vu$, and $\langle u,v\rangle$ is an abelian normal subgroup
of $\langle a,b,c\rangle=\langle u,v,b\rangle$ of index at most two.
In particular, $\langle a,b,c\rangle\ne A_5$.
Conversely, every proper subgroup of $A_5$ is contained in a maximal
subgroup of type $A_4$, $D_{10}$ or $S_3$ \cite{AtlasA5}.
The involutions in $A_4$ belong to the Klein four group, so the product of
three of them has order at most two. In $D_{10}$ and $S_3$, all nonidentity
involutions belong to the nonidentity coset of the cyclic subgroup of
index two, and all elements of that coset have order two.
Thus if $\langle a,b,c\rangle$ is proper, $(abc)^2=1$.
Since the possible element orders in $A_5$ are $1,2,3,5$,
$(abc)^2\ne1$ is equivalent to $\ord(abc)\in\{3,5\}$.
\end{proof}

By the Frobenius character formula, for $g\in A_5$ and $c_0\in C$,
\begin{equation}\label{eq:frobenius-A5}
\#\{(a,b,c)\in C^3:abc=g\}
=\frac{15^3}{60}
\sum_{\chi\in\Irr(A_5)}
\frac{\chi(c_0)^3\chi(g^{-1})}{\chi(1)^2}.
\end{equation}
The relevant character values are as follows \cite{Etingof,AtlasA5}, with
$\varphi=(1+\sqrt5)/2$ and $\varphi'=(1-\sqrt5)/2$:
$$
\begin{array}{c|rrrr}
\chi(1)&2A&3A&5A&5B\\\hline
1&1&1&1&1\\
3&-1&0&\varphi&\varphi'\\
3&-1&0&\varphi'&\varphi\\
4&0&1&-1&-1\\
5&1&-1&0&0
\end{array}
$$
For $\ord(g)=3$, the sum in \eqref{eq:frobenius-A5} equals
$$
1-\frac{1}{25}=\frac{24}{25},
$$
whereas for $\ord(g)=5$ it equals
$$
1-\frac{\varphi+\varphi'}{9}=\frac89.
$$
The numbers of generating triples with product $g$ of order $3$ and $5$
are therefore
$$
\frac{15^3}{60}\cdot\frac{24}{25}=54,
\qquad
\frac{15^3}{60}\cdot\frac89=50,
$$
respectively.

By \eqref{eq:omega}, the kernels correspond to the $\Aut(A_5)$-orbits
of generating triples in $C^3$. Since $\Aut(A_5)\cong S_5$,
any two products of the same order in $\{3,5\}$ are conjugate under $S_5$.
For a fixed $g$, two triples with product $g$ are in the same
$\Aut(A_5)$-orbit if and only if they are in the same
$C_{\Aut(A_5)}(g)$-orbit. The stabilizer of a generating triple
in $\Aut(A_5)$ is $\{1\}$. As
$$
|C_{S_5}((1\ 2\ 3))|=3\cdot2!=6,\qquad
|C_{S_5}((1\ 2\ 3\ 4\ 5))|=5,
$$
the numbers of kernels are
$$
\begin{array}{c|r|r|r}
\ord(g)&
\#\text{ triples with product }g&
|C_{\Aut(A_5)}(g)|&\#\text{ kernels}\\\hline
3&54&6&9\\
5&50&5&10
\end{array}
$$

\subsection{The orbit and permutation images}
For $q:\Gamma\twoheadrightarrow A_5$, the order of $q(w)$ depends only on
$\ker q$, and is invariant under $\cA_\Gamma$ since $q\alpha(w)=q(w)$
for $\alpha\in \cA_\Gamma$.

We have $M(A_5)\cong C_2$ and the Schur cover
$2.A_5\cong\SL_2(\F_5)$ \cite{AtlasA5}.
The inverse image of a Klein four subgroup of $A_5$ is a group of order eight
with a unique involution: the only element of order two in
$\SL_2(\F_5)$ is $-I$, since a matrix satisfying $A^2=I$
is diagonalizable with eigenvalues in $\{1,-1\}$, and $\det A=1$.
The order-eight group has quotient $C_2\times C_2$ by $\{I,-I\}$, so it
is not cyclic and must be isomorphic to $Q_8$.
For distinct nonidentity commuting involutions $a,t\in A_5$, their lifts
are noncommuting elements of $Q_8$, so
$$
[\widetilde a,\widetilde t]\ne1,\qquad M_C(A_5)=\{1\}.
$$
If $q,q':\Gamma\twoheadrightarrow A_5$ satisfy
$\ord(q(w))=\ord(q'(w))$, there exists
$\beta\in\Aut(A_5)$ such that $\beta q'(w)=q(w)$.
We also have $\beta q'(x_i)\in q(x_i)^{A_5}=C$ for every $i$.
Since $M_C(A_5)=\{1\}$, condition (3) of Proposition~\ref{prop:orbit} holds.
Thus the two product-order layers are precisely the two $\cA_\Gamma$-orbits,
of sizes $9$ and $10$. By Theorem~\ref{thm:symmetric},
\begin{equation}\label{eq:A5-full}
\im(\cA_\Gamma\longrightarrow\Sym(\Omega_{A_5}))
=S_9\times S_{10}.
\end{equation}

The Hurwitz action of $B_3=\langle\sigma_1,\sigma_2\mid
\sigma_1\sigma_2\sigma_1=\sigma_2\sigma_1\sigma_2\rangle$ on generating triples
is given by
$$
\begin{aligned}
\sigma_1(a,b,c)&=(b,b^{-1}ab,c),\\
\sigma_2(a,b,c)&=(a,c,c^{-1}bc).
\end{aligned}
$$
For example,
$$
b(b^{-1}ab)c=abc,\qquad
\langle b,b^{-1}ab,c\rangle=\langle a,b,c\rangle.
$$
The inverse Hurwitz transformations are
$$
\sigma_1^{-1}(a,b,c)=(aba^{-1},a,c),\qquad
\sigma_2^{-1}(a,b,c)=(a,bcb^{-1},b).
$$ Both Hurwitz generators commute with the
coordinatewise action of $\Aut(A_5)$ and induce permutations
of $\Omega_{A_5}$.
The corresponding continuous automorphisms of $\Gamma$ satisfy
$$
\begin{aligned}
x_i&\longmapsto x_{i+1},&
x_{i+1}&\longmapsto x_i^{x_{i+1}},&
x_k&\longmapsto x_k\quad(k\ne i,i+1).
\end{aligned}
$$
They fix $w$ and interchange the conjugacy classes of $x_i$ and $x_{i+1}$.
Let
$$
P_3=\ker(B_3\longrightarrow S_3),
\qquad \sigma_i\longmapsto(i\ i+1).
$$
For every pure braid the corresponding automorphism fixes $w$ and sends
each $x_i$ to an element of $x_i^\Gamma$, so the permutation image of $P_3$
is contained in that of $\cA_\Gamma$ (the actions on kernels and on
epimorphisms use inverse conventions).

The joint permutation images on the two layers are
\begin{equation}\label{eq:A5-braid-comparison}
\begin{array}{c|c}
\text{Acting group}&\text{Joint permutation image}\\\hline
P_3\text{ and }\widehat P_3&A_9\times A_{10}\\
B_3&A_9\times S_{10}\\
\cA_\Gamma&S_9\times S_{10}
\end{array}
\end{equation}
The first two images are computed in Appendix~\ref{app:computation}. The finite permutation
representation of $P_3$ extends to $\widehat P_3$ with the same image.

\section{Alternating quotients of \texorpdfstring{$C_3\amalg C_2$}{C3 free product C2}}\label{sec:alternating}
Let $\Gamma=C_3\amalg C_2$, with distinguished generators $x,y$ of orders
$3,2$, respectively, and $w=xy$.
For each positive multiple $m$ of $84$, let $X_m\subseteq\Omega_{A_m}$
consist of the kernels of continuous epimorphisms $q:\Gamma\twoheadrightarrow A_m$
such that $q(x)$, $q(y)$ and $q(w)^{-1}$ have respective cycle types
\begin{equation}\label{eq:homogeneous-types}
3^{m/3},\qquad 2^{m/2},\qquad 7^{m/7}.
\end{equation}
Here $j^{m/j}$ denotes the cycle type consisting of $m/j$ disjoint cycles
of length $j$ and no fixed points. Let $d_m=|X_m|$.
Since $84\mid m$, all three cycle types consist of even permutations.
For $m\geq84$, $\Aut(A_m)\cong S_m$ \cite[Chapter~2]{Wilson}, so
epimorphisms with the same kernel have the same cycle types in \eqref{eq:homogeneous-types}.
If $\alpha\in \cA_\Gamma$, then $q\alpha(x)\in q(x)^{A_m}$,
$q\alpha(y)\in q(y)^{A_m}$ and $q\alpha(w)=q(w)$.
Hence $X_m$ is $\cA_\Gamma$-invariant.

\begin{theorem}\label{thm:alternating}
Let $\Gamma=C_3\amalg C_2$ and $X_m,d_m$ be as above.
For every positive multiple $m$ of $84$ with $X_m\ne\varnothing$,
$$
\im(\cA_\Gamma\longrightarrow\Sym(X_m))=S_{d_m},
$$
and for any finite set of distinct $m$, the joint image is the product of the corresponding symmetric groups.
There exists an integer $m_0$ such that $d_m>0$ whenever $84\mid m$ and $m\geq m_0$,
and the actions give a continuous epimorphism
\begin{equation}\label{eq:alternating-product}
\cA_\Gamma\twoheadrightarrow
\prod_{\substack{84\mid m\\m\geq m_0}}S_{d_m}.
\end{equation}
Moreover,
\begin{equation}\label{eq:growth-limit}
\lim_{\substack{m\to\infty\\84\mid m}}
\frac{\log d_m}{\log(m!)}=\frac{1}{42}.
\end{equation}
\end{theorem}

\subsection{Vanishing of the reduced obstruction}
Write $D_j$ for the $S_m$-conjugacy class of cycle type $j^{m/j}$,
$j=2,3,7$. Let $g\in D_j$.
For $j=2$, every transposition in the disjoint cycle decomposition of $g$
belongs to $C_{S_m}(g)\setminus A_m$.
For $j=3,7$, if $(a_1\ \cdots\ a_j)$ and $(b_1\ \cdots\ b_j)$
are two cycles of $g$, then
$$
(a_1\ b_1)\cdots(a_j\ b_j)\in C_{S_m}(g)\setminus A_m.
$$
Hence $D_j$ is a single $A_m$-conjugacy class for each $j=2,3,7$.

We have $M(A_m)\cong C_2$ for $m\geq84$. Let
$$
y_0=(1\ 2)(3\ 4)\cdots(m-1\ m),\qquad t=(1\ 3)(2\ 4).
$$
Then $y_0,t\in A_m$ and $t\in C_{A_m}(y_0)$.
In the Schur double cover $2.S_m$ with central involution $\varepsilon$,
the lifts $s_i$ of $(i\ i+1)$ satisfy \cite[Section~4.1]{Fayers}
$$
s_i^2=1,\qquad s_i s_{i+1}s_i=s_{i+1}s_i s_{i+1},\qquad
s_i s_j=\varepsilon s_j s_i\quad (|i-j|>1).
$$
The inverse image of $A_m$ is a Schur cover of $A_m$.
Let $a,b$ be lifts of disjoint transpositions $\tau_1,\tau_2$.
There exists $g\in S_m$ such that
$$
\tau_1^g=(1\ 2),\qquad \tau_2^g=(3\ 4).
$$
For any lift $\widetilde g$ of $g$ in $2.S_m$,
$$
a^{\widetilde g}=\varepsilon^u s_1,\qquad
b^{\widetilde g}=\varepsilon^v s_3,
\qquad u,v\in\{0,1\}.
$$
Since $s_1s_3=\varepsilon s_3s_1$ and $\varepsilon$ is central,
$$
(ab)^{\widetilde g}
=\varepsilon^{u+v}s_1s_3
=\varepsilon^{u+v+1}s_3s_1
=(\varepsilon ba)^{\widetilde g}.
$$
Hence
\begin{equation}\label{eq:double-cover}
ab=\varepsilon ba.
\end{equation}

Let $a,b$ lift $(1\ 2)$ and $(3\ 4)$, respectively, and let $\widetilde t$
lift $t$. Since conjugation by $t$ interchanges these two transpositions,
$$
a^{\widetilde t}=\lambda b,\qquad b^{\widetilde t}=\mu a,
\qquad\lambda,\mu\in\{1,\varepsilon\}.
$$
Since $t^2=1$, $\widetilde t^2$ lies in the central kernel and
$a=a^{\widetilde t^2}=\lambda\mu a$. Hence $\lambda\mu=1$ and
$$
(ab)^{\widetilde t}=\lambda\mu ba=\varepsilon ab.
$$
Let $r,s$ be lifts of $(1\ 3),(2\ 4)$, respectively, so
$\widetilde t\in rs\langle\varepsilon\rangle$.
If $d$ lifts any constituent transposition of $y_0$ other than
$(1\ 2),(3\ 4)$, then by \eqref{eq:double-cover},
$$
drs=\varepsilon rds=\varepsilon^2 rsd=rsd.
$$
Let $d_i$ lift $(2i-1\ \ 2i)$ for $3\leq i\leq m/2$, and
$\widetilde y_0=ab d_3\cdots d_{m/2}$. We have
$$
\widetilde y_0^{\widetilde t}
=(ab)^{\widetilde t}d_3\cdots d_{m/2}
=\varepsilon ab d_3\cdots d_{m/2}
=\varepsilon\widetilde y_0.
$$
Thus
\begin{equation}\label{eq:alternating-commutator}
[\widetilde y_0,\widetilde t]=\varepsilon.
\end{equation}
Let $q$ represent a kernel in $X_m$ and $(a_1,a_2)=(q(x),q(y))$.
Since $D_2$ is a single $A_m$-conjugacy class, there exists $g\in A_m$
such that $a_2=y_0^g$. We have $t^g\in C_{A_m}(a_2)$, and for a lift
$\widetilde g$ of $g$, \eqref{eq:alternating-commutator} gives
$$
[\widetilde y_0^{\widetilde g},\widetilde t^{\widetilde g}]
=[\widetilde y_0,\widetilde t]^{\widetilde g}
=\varepsilon^{\widetilde g}=\varepsilon.
$$
Thus $\varepsilon\in B_{a,A_m}$ and $B_{a,A_m}=M(A_m)$.
If $q,q'$ represent kernels in $X_m$, their products $q(w)$ and $q'(w)$
have the same cycle type. There exists $\beta\in\Aut(A_m)$
such that $q(w)=\beta q'(w)$. Since $D_3,D_2$ are $A_m$-conjugacy classes,
$$
\beta q'(x)\in q(x)^{A_m},\qquad
\beta q'(y)\in q(y)^{A_m}.
$$
By Proposition~\ref{prop:orbit}, every nonempty $X_m$ is an orbit of $\cA_\Gamma$.
Theorem~\ref{thm:symmetric} gives
$$
\im(\cA_\Gamma\longrightarrow\Sym(X_m))=S_{d_m}.
$$
Since the $A_m$ are pairwise nonisomorphic, for any finite set $I$ of admissible degrees with $X_m\ne\varnothing$ for $m\in I$,
$$
\cA_\Gamma\twoheadrightarrow\prod_{m\in I}S_{d_m}.
$$

\subsection{Asymptotic existence and growth}
Consider the triangle group
$$
\Delta(3,2,7)=\langle X,Y,Z\mid X^3=Y^2=Z^7=XYZ=1\rangle.
$$
The map defined by
$$
q\longmapsto(q(x),q(y),q(w)^{-1})
$$
is a bijection between the epimorphisms in the definition of $X_m$ and the triples
$$
\{(a,b,c)\in D_3\times D_2\times D_7:abc=1,\ \langle a,b,c\rangle=A_m\}.
$$
Since $c=(ab)^{-1}$, the triple generates $A_m$ if and only if $a,b$ do.

\begin{quotedlemma}[Liebeck--Shalev, triangle-group case]
Let $r_1,r_2,r_3\geq2$ be integers with
$\mu=1-\sum_{i=1}^3 r_i^{-1}>0$.
For each $m$ in a sequence tending to infinity, let $L_i\subseteq S_m$
be the conjugacy class of type $r_i^{a_i}1^{f_i}$, where
$r_i a_i+f_i=m$ and $a_i,f_i\geq0$. Suppose that the $f_i$ are bounded
as $m$ varies and that $\prod_{i=1}^{3}\mathop{\mathrm{sgn}}\nolimits(L_i)=1$.
Let
$$
T_m=\{(g_1,g_2,g_3)\in L_1\times L_2\times L_3:g_1g_2g_3=1\}.
$$
Then
$$
|T_m|=\frac{|L_1||L_2||L_3|}{m!}\bigl(2+O(m^{-\mu})\bigr),
$$
and
$$
\frac{\#\{(g_i)_i\in T_m:\langle g_1,g_2,g_3\rangle\supseteq A_m\}}{|T_m|}
=1-O(m^{-\mu}).
$$
\end{quotedlemma}
See \cite[Theorems~3.3 and~1.9]{LiebeckShalev}.

Apply the lemma with $(r_1,r_2,r_3)=(3,2,7)$, $L_i=D_{r_i}$,
$f_i=0$ and $84\mid m$. The classes $D_j$ consist of even permutations and
$$
\mu=1-\frac13-\frac12-\frac17=\frac1{42}.
$$
All limits below are along multiples of $84$.
We obtain
\begin{equation}\label{eq:LS-count}
\#\{(a,b,c)\in D_3\times D_2\times D_7:abc=1\}
\sim \frac{2|D_2||D_3||D_7|}{m!}.
\end{equation}
By the second assertion of the lemma, $\langle a,b,c\rangle=A_m$ for a proportion tending to $1$ of the triples in \eqref{eq:LS-count}, since $D_j\subseteq A_m$ for $j=2,3,7$. Hence
\begin{equation}\label{eq:generating-triple-asymptotic}
\begin{aligned}
&\#\{(a,b,c)\in D_3\times D_2\times D_7:abc=1,\langle a,b,c\rangle=A_m\}\\
&\hspace{25mm}\sim\frac{2|D_2||D_3||D_7|}{m!}.
\end{aligned}
\end{equation}
If $\beta\in\Aut(A_m)$ fixes $a,b,c$ of a generating triple, then $\beta=1$. Every orbit therefore has size $|\Aut(A_m)|=m!$, and by \eqref{eq:omega},
\begin{equation}\label{eq:degree-asymptotic}
d_m\sim\frac{2|D_2||D_3||D_7|}{(m!)^2}.
\end{equation}

For $j=2,3,7$, the centralizer in $S_m$ of a permutation of type $j^{m/j}$
has order $j^{m/j}(m/j)!$: a centralizing permutation permutes the $m/j$
cycles and chooses a cyclic shift on each of them. Thus
$$
|D_j|=\frac{m!}{j^{m/j}(m/j)!}.
$$
By Stirling's formula,
$$
\begin{aligned}
\log\bigl(j^{m/j}(m/j)!\bigr)
&=\frac mj\log j+\frac mj\left(\log\frac mj-1\right)+O(\log m)\\
&=\frac mj(\log m-1)+O(\log m)\\
&=\frac1j\log(m!)+O(\log m).
\end{aligned}
$$
Hence
$$
\log|D_j|=\left(1-\frac1j\right)\log(m!)+O(\log m).
$$
By \eqref{eq:degree-asymptotic}, $d_m>0$ for sufficiently large $m$. Taking logarithms gives
$$
\begin{aligned}
\log d_m
&=\sum_{j\in\{2,3,7\}}\log|D_j|-2\log(m!)+O(1)\\
&=\left(1-\frac12-\frac13-\frac17\right)\log(m!)+O(\log m)\\
&=\frac1{42}\log(m!)+O(\log m).
\end{aligned}
$$
Equation \eqref{eq:growth-limit} follows, with $d_m\to\infty$.
For $m_0$ such that $d_m>0$ for all multiples $m\geq m_0$ of $84$,
projection in \eqref{eq:all-simple-quotients} onto the factors $\Sym(X_m)$ gives \eqref{eq:alternating-product}.

The exponent $1/42$ is the negative orbifold Euler characteristic of the $(2,3,7)$ signature.

\begin{corollary}\label{cor:not-fg}
The profinite group $\cA_{C_3\amalg C_2}$ is not topologically finitely generated.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:alternating}, $d_m\geq2$ for all sufficiently large multiples $m$ of $84$.
The sign maps $S_{d_m}\twoheadrightarrow C_2$ and \eqref{eq:alternating-product} give continuous epimorphisms
$$
\cA_{C_3\amalg C_2}\twoheadrightarrow\prod_{\mathbb N} C_2
\twoheadrightarrow C_2^r\qquad(r\geq1).
$$
Since $C_2^r$ requires $r$ generators, the minimal numbers of generators of the finite quotients
of $\cA_{C_3\amalg C_2}$ are unbounded.
\end{proof}

\section*{Concluding remarks}
\begin{itemize}
\item For which words $W\in F_n$ does $\delta_W=1$ imply that, for every
epimorphism $\pi:G\twoheadrightarrow J$ of finite groups and every
generating tuple $(a_i)_i$ of $G$ with $\pi(a_i)=j_i$, there exist
$h_i\in G$ such that
$$
\begin{gathered}
\pi(h_i)=c_i,\qquad\langle a_1^{h_1},\ldots,a_n^{h_n}\rangle=G,\\
W(a_1^{h_1},\ldots,a_n^{h_n})=W(a_1,\ldots,a_n)?
\end{gathered}
$$
Here the marked tuples $(j_i)_i$ and $(j_i^{c_i})_i$ both generate $J$ and
$$
W(j_1,\ldots,j_n)=W(j_1^{c_1},\ldots,j_n^{c_n}).
$$
\item What additional obstructions arise for general words, as in the
commutator example in Section~\ref{sec:finite-proof}?
\item What lifting criteria hold for subgroups of profinite automorphism
groups fixing other words?
\end{itemize}

\appendix
\section{Explicit braid permutation computations}\label{app:computation}
We use the elementary Hurwitz transformation
$$
(a,b)\longmapsto(b,b^{-1}ab).
$$

\subsection{Numbering the kernels and determining the images}\label{app:braid-labels}
Let $C$ be the class of double transpositions in $A_5$.
Order the elements of $S_5$ lexicographically by their one-line representations,
and use the induced lexicographic order on $C^3$.
For $k=3,5$, let
$$
Y_k=\{(a,b,c)\in C^3:\langle a,b,c\rangle=A_5,\ \ord(abc)=k\}.
$$
Each orbit of simultaneous $S_5$-conjugation on $Y_k$ is assigned the
least triple in the orbit as its representative. In increasing order,
these representatives are numbered from $1$ to $9$ for $k=3$
and from $1$ to $10$ for $k=5$.

Write $a,b$ for the permutations induced by $\sigma_1^2,\sigma_2^2$, respectively,
on each numbered set. The computation gives
$$
\begin{array}{c|l}
\text{Number of points}&\text{Permutations}\\\hline
9&a=(2\ 3\ 4)(5\ 6\ 9\ 7\ 8),\\
 &b=(1\ 4\ 5\ 8\ 3)(2\ 6\ 7)\\[1mm]
10&a=(3\ 5\ 4)(6\ 8\ 7\ 10\ 9),\\
 &b=(1\ 8\ 3\ 4\ 10)(2\ 6\ 9)
\end{array}
$$
In each case, $a^5$ is a three-cycle. The conjugacy orbits
$(a^5)^{\langle a,b\rangle}$ have respective sizes $168$ and $240$.
Since
$$
2\binom d3=\frac{d(d-1)(d-2)}3
=\begin{cases}
168&d=9,\\
240&d=10,
\end{cases}
$$
each orbit consists of all three-cycles in $S_d$.
The three-cycles generate $A_d$, so the projections of the image of
$P_3$ onto the two symmetric groups contain $A_9$ and $A_{10}$.

$$
B_3/\langle\!\langle\sigma_1^2,\sigma_2^2\rangle\!\rangle
\cong
\langle\sigma_1,\sigma_2\mid
\sigma_1^2=\sigma_2^2=1,\ 
\sigma_1\sigma_2\sigma_1=\sigma_2\sigma_1\sigma_2\rangle
\cong S_3.
$$
Hence
$$
P_3=\langle g^{-1}\sigma_i^2g:g\in B_3,\ i=1,2\rangle.
$$
Let $\rho_d:B_3\to S_d$ be the permutation representation for $d=9,10$.
For every $g\in B_3$ and $i=1,2$,
$$
\mathop{\mathrm{sgn}}\nolimits(\rho_d(g^{-1}\sigma_i^2g))
=\mathop{\mathrm{sgn}}\nolimits(\rho_d(\sigma_i))^2=1.
$$
Thus
$$
\im P_3\leq A_9\times A_{10},\qquad
\mathop{\mathrm{pr}}\nolimits_1(\im P_3)=A_9,\qquad
\mathop{\mathrm{pr}}\nolimits_2(\im P_3)=A_{10}.
$$
As $A_9$ and $A_{10}$ are nonisomorphic nonabelian simple groups,
Lemma~\ref{lem:hall} applied to these two projections gives
$\im P_3=A_9\times A_{10}$.

For both elementary Hurwitz generators the computed signs are $+1$
on the $9$-point layer and $-1$ on the $10$-point layer. Thus
$$
A_9\times A_{10}<\im B_3\leq A_9\times S_{10}.
$$
Since $[A_9\times S_{10}:A_9\times A_{10}]=2$, we have
$\im B_3=A_9\times S_{10}$.

\subsection{Reproducible computation}
The script \texttt{a5\_braid\_action.py} uses the Python standard library.
It enumerates $C^3$, computes the generated subgroup of each triple,
and assigns labels to simultaneous conjugacy orbits as in Appendix~\ref{app:braid-labels}.
For a representative $t$ with label $i$, the label of $\sigma_j(t)$
gives $\sigma_j(i)$. The squares of these permutations give $a,b$.

To compute the conjugacy orbit of $a^5$ in $S_d$, use
$$
R_0=\{a^5\},\qquad
R_{l+1}=R_l\cup\{z^a:z\in R_l\}\cup\{z^b:z\in R_l\}.
$$
Since $a$ and $b$ have finite order, the sequence stabilizes at
$(a^5)^{\langle a,b\rangle}$. The script verifies the signs of
$\sigma_1,\sigma_2$ and the cycle types of the permutations in this orbit.
The output gives the following values:
$$
\begin{array}{c|r|r|r}
k&\#\text{ kernels}&|Y_k|&|(a^5)^{\langle a,b\rangle}|\\\hline
3&9&1080&168\\
5&10&1200&240
\end{array}
$$
The code uses labels starting at zero; the displayed cycles use labels
starting at one. See \texttt{a5\_braid\_action\_output.log}.

\section{Exact counting in the \texorpdfstring{$S_5$}{S5} example}\label{app:s5-computation}
The script \texttt{s5\_exact\_counts.py} forms the $120$ permutations in $S_5$
and the three $A_5$-conjugacy orbits $O,O',V$ of Section~\ref{sec:s5-counting}.
For each $(x,y)$ in either $O\times V$ or $O'\times V$, it computes
$\langle x,y\rangle$ by successive right multiplication by $x,y$ starting
from $\{1\}$. Each subgroup is stored as a set of permutations.

For $D\in\{O,O'\}$, the script records the table
$$
(g,H)\longmapsto
\#\{(x,y)\in D\times V:xy=g,\ \langle x,y\rangle=H\}.
$$
The two tables are equal. For $H=S_5$, the entries are as follows:
$$
\begin{array}{c|r|r}
\text{Cycle type of }g & \text{Number of }g & |T_{(O,V)}(g;S_5)|\\\hline
(1,1,1,1,1)&1&0\\
(2,1,1,1)&10&6\\
(2,2,1)&15&0\\
(3,1,1)&20&0\\
(3,2)&20&6\\
(4,1)&30&2\\
(5)&24&0
\end{array}
$$
The script also verifies
$$
\begin{aligned}
\#\{(x,y)\in O\times V:\langle x,y\rangle=S_5\}&=240,\\
\#\{(x,y)\in O\times V:\langle x,y\rangle\ne S_5\}&=120,\\
\#\{\langle x,y\rangle:(x,y)\in O\times V,\ \langle x,y\rangle\ne S_5\}&=6.
\end{aligned}
$$
Each of the six proper generated subgroups has order $20$.
For $H=N_{S_5}(\langle a\rangle)$ and $g=(2\ 3\ 5\ 4)$ as in Section~\ref{sec:s5-counting},
$$
|T_{(O,V)}(g;H)|=|T_{(O',V)}(g;H)|=2.
$$
See \texttt{s5\_exact\_counts\_output.log}.
The programs and their outputs are provided as supplementary files.

\end{document}